\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Maximal Lyapunov exponents of switched differential-algebraic equations under structurally aligned singular perturbations},
 pdfauthor={Haibo Lu},
 pdfkeywords={switched DAE, singular perturbation, Lyapunov exponent, product boundedness}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\numberwithin{equation}{section}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\spn}{span}
\DeclareMathOperator{\dist}{dist}
\newcommand{\R}{\mathbb R}
\newcommand{\A}{\mathcal A}
\newcommand{\M}{\mathcal M}
\newcommand{\PP}{\mathcal P}
\newcommand{\Ss}{\mathcal S}
\newcommand{\ee}{\varepsilon}
\newcommand{\E}{\mathbb E}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\dt}{\mathrm{d}}
\newcommand{\ep}{\mathrm{e}}
\title[Maximal Lyapunov exponents of switched DAEs]{Maximal Lyapunov exponents of switched differential-algebraic equations under structurally aligned singular perturbations}
\author{Haibo Lu}
\address{Shanghai Institute of Technology}
\date{}
\begin{document}
\begin{abstract}
We study the maximal Lyapunov exponent of a switched differential-algebraic
equation (DAE) with finitely many regular, impulse-free modes. Switching
may be arbitrarily fast, and the modes need not commute. We replace
each projection by decay at rate $1/\ee$ on the projector's kernel
while preserving the flow on the consistency space.
We prove that as $\ee\downarrow0$ the perturbed exponent
converges to the supremum of the periodic DAE growth rates. This limit
equals the maximal DAE exponent whenever the latter is finite.
In a simultaneous block triangularization of the projectors and flow
matrices with irreducible diagonal blocks, equality fails precisely when
projection products are unbounded on the full space but bounded on every
diagonal block. A two-mode DAE in dimension three has exponent $+\infty$
and limit $-1$. For rational data of variable dimension, equality is
decidable for two modes and undecidable for three.
\end{abstract}
\maketitle

\section{The singular limit under arbitrary switching}\label{sec:intro}

When a differential-algebraic equation (DAE) switches modes, the state
may have to jump to satisfy a new algebraic constraint. One can
approximate the jump by rapid relaxation along the kernel of the
consistency projector. Over any fixed positive time in the new mode,
the perturbed state converges to the DAE state as the relaxation rate
tends to infinity. Under arbitrary switching, however, the next switch
may occur before the state has had time to relax. Trenn, Haidar, Mason
and Sigalotti~\cite[Sections I and VI]{THMS} conjectured that the maximal
Lyapunov exponent of this approximation converges to that of the DAE.

We prove that the limit is the supremum of the growth rates of periodic
DAE signals. For a finite DAE exponent this answers the conjecture
affirmatively. We also show that the DAE exponent is negative if and
only if all sufficiently small perturbations satisfy a common exponential
decay estimate. With the extended values of \cite[Definition 2]{THMS},
equality fails precisely when the DAE transitions are unbounded in
norm at every positive time while the periodic rates have a common
finite upper bound.

\subsection{Systems and growth rates}\label{sec:modes}
Let $\M$ be a finite nonempty set of modes and let $n\ge1$. We study
$E_{\sigma(t)}\dot x=A_{\sigma(t)}x$ on $\R^n$ with the solution
convention of \cite[Section II]{THMS}. In each mode $p\in\M$ we
assume that the pencil $sE_p-A_p$ is regular and satisfies the
impulse-free degree condition $\deg\det(sE_p-A_p)=\rank E_p$.
We allow ranks $0$ and $n$. By \cite[Section II-A]{THMS}, the
pencil has a quasi-Weierstrass form
\[
 S_p E_p T_p=\diag(I_{\ell_p},0),\qquad
 S_p A_p T_p=\diag(J_p,I_{n-\ell_p})
\]
with $S_p,T_p$ invertible and $0\le\ell_p\le n$. We denote the
consistency projector $\Pi_p$ and the flow matrix $A_p^{\mathrm{diff}}$
of \cite[Section II-B]{THMS} by $P_p$ and $D_p$, respectively. Thus
\[
 P_p=T_p\diag(I_{\ell_p},0)T_p^{-1},\qquad
 D_p=T_p\diag(J_p,0)T_p^{-1}.
\]
The ranks may depend on $p$. We use only the identities
\begin{equation}\label{eq:support}
 P_p^2=P_p,\qquad D_pP_p=P_pD_p=D_p .
\end{equation}
These identities include ordinary differential modes ($P_p=I$) and
purely algebraic modes ($P_p=0$). On an interval of length $t>0$ in
mode $p$, the DAE transition $F_p(t)$ and its structurally aligned
perturbation $F_p^\ee(t)$ at rate $1/\ee$ \cite[Definition 7]{THMS}
are given by
\begin{equation}\label{eq:flows}
 F_p(t)=\ep^{tD_p}P_p,\qquad
 F_p^\ee(t)=\ep^{tG_p^\ee},\qquad
 G_p^\ee=D_p+\ee^{-1}(P_p-I).
\end{equation}

We allow piecewise constant signals with finitely many jumps on every
compact interval and impose no positive minimum dwell time. The
parameter $\ee$ is fixed throughout each evolution. We take the initial
state before the first projection and the terminal state just before
a possible switch. With $F_p^0=F_p$, the sets of transition matrices
are $\Ss_0^\ee=\{I\}$ and, for $t>0$ and $\ee\ge0$,
\begin{equation}\label{eq:words}
 \Ss_t^\ee=\left\{
 F_{p_m}^\ee(t_m)\cdots F_{p_1}^\ee(t_1)
 \ \middle|\
 \begin{gathered}
 m\ge1,\quad p_i\in\M,\quad t_i>0,\\
 t_1+\cdots+t_m=t
 \end{gathered}
 \right\}.
\end{equation}
Even for fixed $t$, the number $m$ of intervals is unrestricted.
By \eqref{eq:support} we can split an interval or merge consecutive
intervals in the same mode. Hence $\Ss_{s+t}^\ee=\Ss_t^\ee\Ss_s^\ee$.
We can also repeat any product in \eqref{eq:words} periodically, merging
equal modes at the joins if necessary.

We compare growth under arbitrary switching with growth under
periodic repetition. Fix an induced matrix norm and write $\rho$
for the spectral radius.
\begin{definition}\label{def:rates}
For $t>0$ we define the worst norm and its exponential growth rate by
\[
 M_\ee(t)=\sup_{\Phi\in\Ss_t^\ee}\norm{\Phi},\qquad
 b_\ee(t)=\frac{\log M_\ee(t)}{t}.
\]
The maximal Lyapunov exponent is
$\lambda_\ee=\limsup_{t\to\infty} b_\ee(t)$.
For the DAE we denote the supremum of the periodic growth rates by
\begin{equation}\label{eq:beta}
 \beta=\sup_{t>0}\ \sup_{\Phi\in\Ss_t^0}\frac{\log\rho(\Phi)}{t}.
\end{equation}
We take $\log 0=-\infty$ and allow an infinite supremum.
\end{definition}
Equivalent norms give the same exponent. For fixed $\ee>0$,
\[
 \max_p\alpha(G_p^\ee)\le\lambda_\ee\le\max_p\norm{G_p^\ee}<\infty ,
\]
where $\alpha$ is the spectral abscissa. The lower bound follows by
holding one mode constant and the upper bound by multiplying the
estimates $\norm{F_p^\ee(t)}\le\ep^{t\norm{G_p^\ee}}$. For the DAE,
repeating $\Phi\in\Ss_T^0$ gives $M_0(mT)\ge\rho(\Phi)^m$, so
$\beta\le\lambda_0$.

For the signals in \eqref{eq:words}, the exponents of
Definition~\ref{def:rates} and the common rate $1/\ee$, our question is
\begin{equation*}\tag{Q}\label{eq:question}
 \lim_{\ee\downarrow0}\lambda_\ee\ \stackrel{?}{=}\ \lambda_0
 \qquad\text{in }\R\cup\{-\infty,+\infty\}.
\end{equation*}
We first take the supremum over signals at each time, then the
long-time exponent for each fixed $\ee$, and finally the singular
limit. In
\cite[Sections I and VI]{THMS} the authors conjecture that the gap
vanishes, without distinguishing finite from infinite exponents.
We use \eqref{eq:question} to formulate the question in the extended
real line. By \cite[Definition 9 and Theorem 12]{THMS}, equality
holds when the matrices in $\bigcup_{t\ge0}\Ss_t^0$ commute pairwise.
Definition~7 of \cite{THMS} allows any positive scalar rate tending
to infinity for a single mode. In Corollary~\ref{cor:unequal} we allow
each mode to have its own such rate.

\subsection{Main results}
To compare $\lambda_0$ with $\beta$, we need to know where products
of consistency projectors can be unbounded. A matrix family is \emph{product
bounded} if one constant bounds the norms of all its finite products.
To compare these products on the full space and on invariant quotients,
we choose a flag
\begin{equation}\label{eq:flag}
 0=V_0\subsetneq V_1\subsetneq\cdots\subsetneq V_r=\R^n
\end{equation}
invariant under every $P_p$ and $D_p$. We refine the flag until the
induced family on each $V_j/V_{j-1}$ is irreducible over $\R$, that is,
its only common invariant subspaces are zero and the whole quotient.
This is possible in finite dimensions.

For a matrix $X$ preserving the flag, let $X^{(j)}$ denote the induced
map on $V_j/V_{j-1}$. In an adapted basis these maps are the diagonal
blocks of $X$. Write $\PP=\{P_p:p\in\M\}$ and
$\PP_j=\{P_p^{(j)}:p\in\M\}$. The periodic rates in \eqref{eq:beta}
depend only on the diagonal blocks. We show that the singular limit
has the same property.
\begin{theorem}\label{thm:main}
For the finite family in \eqref{eq:support}--\eqref{eq:words},
\begin{equation}\label{eq:main}
 \lim_{\ee\downarrow0}\lambda_\ee
 =\beta=\max_{1\le j\le r}\lambda_0^{(j)},
\end{equation}
where $\lambda_0^{(j)}$ is the DAE exponent computed on $V_j/V_{j-1}$.
Moreover,
\begin{align}
 \lambda_0=+\infty
 &\quad\Longleftrightarrow\quad \PP\text{ is not product bounded},
 \label{eq:criterion-full}\\
 \beta=+\infty
 &\quad\Longleftrightarrow\quad
 \text{some }\PP_j\text{ is not product bounded}.\label{eq:criterion-block}
\end{align}
If $\PP$ is product bounded, then $\beta=\lambda_0$.
Consequently \eqref{eq:question} fails precisely when
$\PP$ has unbounded products but every $\PP_j$ is product bounded.
If all $P_p=0$, the three quantities in \eqref{eq:main} and $\lambda_0$
equal $-\infty$.
\end{theorem}

In particular, $\lim_{\ee\downarrow0}\lambda_\ee$ and $\lambda_0$
cannot be distinct finite numbers. If they differ, the projectors
and flow matrices have a common nonzero proper invariant subspace.
For every common invariant flag \eqref{eq:flag} of the $P_p$ and $D_p$
with irreducible successive quotients, at least one off-diagonal block
of the projection products is then unbounded.

To see how such a block can affect growth over long but finite times,
we estimate $M_\ee(t)$ uniformly in the number and positions of the
switches.
\begin{theorem}\label{thm:time}
Suppose $\beta\in\R$. There is a constant $C\ge1$ such that for
all $0<\ee\le1$ and $t>0$,
\begin{equation}\label{eq:poly}
 M_\ee(t)\le C(1+Lt)^{r-1}\ep^{(\beta+C\ee)t},\qquad
 L=\begin{cases}1&\text{if $\PP$ is product bounded},\\
                 \ee^{-1}&\text{otherwise}.
   \end{cases}
\end{equation}
In particular, $\lambda_\ee\le\beta+C\ee$ for $0<\ee\le1$.

For every family in Theorem~\ref{thm:main}, $M_\ee(t)\to M_0(t)$
as $\ee\downarrow0$ for each fixed $t>0$. For every prescribed
sequence $\ee_\nu\to0^+$, the set of extended real limits of
$b_{\ee_\nu}(t_\nu)$ over all sequences $t_\nu\to\infty$ is exactly
\begin{equation}\label{eq:cluster}
 [\beta,\lambda_0].
\end{equation}
\end{theorem}

The endpoints $\beta$ and $\lambda_0$ also describe growth along
individual signals. For a DAE signal $\sigma$, let $N_\sigma(t)$ be
the number of constant intervals on $[0,t)$, including the first,
after merging adjacent equal modes. Among signals satisfying
$\log N_\sigma(t)=o(t)$, the supremum of the upper exponential growth
rates of the transition matrices is $\beta$ by \eqref{eq:signal}.
Over all signals and unit initial vectors, the supremum of the upper
growth rates of trajectories is $\lambda_0$ by \eqref{eq:individual}.
If $\lambda_0=+\infty$, a single signal and vector attain it.

The proof of \eqref{eq:poly} rests on the expansion
\[
 I+\ee G_p^\ee=P_p+\ee D_p=F_p(\ee)+O(\ee^2).
\]
For finite $\beta$, we first use traces against finitely many DAE
products in \eqref{eq:tr} to obtain the uniform bound
\eqref{eq:blockbd}. On each quotient the supremum
$\sup_{t\ge0,\ \Phi\in\Ss_t^0}\ep^{-\beta t}\norm{\Phi^{(j)}x}$
then defines a norm. By concatenation, every DAE factor of duration
$s$ has norm at most $\ep^{\beta s}$ on that quotient.
Using the expansion in Lemma~\ref{lem:euler}, we obtain a common
upper rate $\beta+O(\ee)$ for the perturbed factors, even for $s<\ee$.

For convergence at fixed times, we write the perturbed exponentials
as Poisson averages of powers of $P_p+\ee D_p$. The distribution of
the total number of factors depends only on $t/\ee$. When $\PP$ is
product bounded, we rescale the sampled durations to prove convergence
of the closed convex hulls of the transition sets.

Three consequences illustrate the different roles of the projectors
and the flows.
\begin{itemize}
\item For the same two projectors, we obtain $\beta=-1$ in
\eqref{eq:counter} and $\beta=+\infty$ by the argument following
\eqref{eq:return}.
For fixed projectors admitting a discrepancy, the flows for which
equality fails form a proper algebraic subset of those satisfying
\eqref{eq:support}. By Proposition~\ref{prop:flows}, from any such
exceptional tuple we can obtain $\beta=+\infty$ by a rank-one change
to one flow.
\item If some $P_p\ne0$, then by \eqref{eq:fast},
$\lim_{\ee\downarrow0}\ee\lambda_\ee>0$ if and only if some
projection product has spectral radius greater than one.
\item For two projectors $P,Q$, a discrepancy requires $\rho(PQ)\le1$.
In this case we form $f$ from the characteristic polynomial of $PQ$
by reducing each unit-circle multiplicity to one, as in
\eqref{eq:polytest}. By \eqref{eq:two}, the remaining conditions are
$N=f(PQ)\ne0$ and $\tr(YN)=0$ for every $Y$ in a basis of the unital
algebra generated by the projectors and flow matrices. For rational
data of variable dimension, \eqref{eq:question} is decidable for two
modes and undecidable for three, even with equal projector ranks
(Proposition~\ref{prop:two} and Theorem~\ref{thm:decide}).
\end{itemize}

\subsection{Relation to earlier results}
Mironchenko, Wirth and Wulff~\cite[p.~5975 and eq.~(13)]{MWW} studied
stabilization by choosing a time-dependent signal. Their ODE approximation has the form
\eqref{eq:flows}, as observed after Definition~7 in \cite{THMS}.
In \eqref{eq:question} we take the supremum over all signals at each
time horizon.

For a fixed splitting and an exponentially stable switched fast
subsystem, Chitour, Haidar, Mason and Sigalotti~\cite[Assumption 7
and Theorem 9]{CHMS} prove, in particular, that their reduced and
perturbed systems satisfy
$\lambda(\bar\Sigma)\le\liminf_{\ee\downarrow0}\lambda(\Sigma^\ee)$.
The inequality can be strict. In their Example~15,
$\lambda(\bar\Sigma)=-1$, whereas an auxiliary lower bound yields
$\liminf_{\ee\downarrow0}\lambda(\Sigma^\ee)>0$.

Haidar, Chitour, Daafouz, Mason and Sigalotti~\cite{HCDMS} allow a
compact set $\mathcal K$ of modes with mode-dependent splittings and
resets. Suppose the fast blocks are Hurwitz. Denote their perturbed
and reduced systems with minimum dwell time $\tau$ by
$\Sigma^\ee_{\mathcal K,\tau}$ and $\bar\Sigma_\tau$, respectively.
By \cite[Corollary 1]{HCDMS}, for every fixed $\tau>0$ we have
$\lim_{\ee\downarrow0}\lambda(\Sigma^\ee_{\mathcal K,\tau})
=\lambda(\bar\Sigma_\tau)$.
For $\tau=0$, \cite[Theorem 1(2)]{HCDMS} gives the lower bound
\[
 \lambda(\bar\Sigma_0)\le
 \liminf_{\ee\downarrow0}\lambda(\Sigma^\ee_{\mathcal K,0})
\]
if both $\{R_p\}$ and $\{R_pP_p\}$ are product bounded.
Here $R_p$ is the reset on leaving mode $p$, and in the original
coordinates $P_p$ projects onto the slow space along the fast space
\cite[Sections 2.3 and 3.2]{HCDMS}. In \eqref{eq:flows} with
$0<\ell_p<n$ in every mode, the fast blocks are $-I$ and the two
families are $\{I\}$ and $\PP$.

In this specialization $\lambda(\bar\Sigma_0)=\lambda_0$.
To see this, let $U_p$ consist of the first $\ell_p$ columns of $T_p$
and $C_p$ of the first $\ell_p$ rows of $T_p^{-1}$. Then $P_p=U_pC_p$,
and the reduced jump from $p$ to $q$ is $C_qU_p$. For a word starting
in $p$ and ending in $q$, the DAE and reduced products satisfy
\[
 \Phi=U_q\bar\Phi C_p,\qquad \bar\Phi=C_q\Phi U_p .
\]
An extra terminal switch to $r$ replaces $C_q$ by $C_r$ in the
expression for the reduced product. Since every word can end inside
its last mode and the outer factors are uniformly bounded, the two
exponents agree.

The upper bound for $\tau=0$ in \cite[Theorem 2(2)]{HCDMS},
$\limsup_{\ee\downarrow0}\lambda(\Sigma^\ee_{\mathcal K,0})
\le\lambda(\widetilde\Sigma)$, involves a reduced system with
additional jumps. It requires $\widetilde\lambda(\widehat\Sigma)<0$
for an auxiliary fast system $\widehat\Sigma$. By definition
\cite[Section 3.3, p.~9, after (7)]{HCDMS},
\begin{equation*}\tag{S}\label{eq:switch-time}
 \widetilde\lambda(\widehat\Sigma)
 =\limsup_{s\to\infty}
 \ \sup_{\substack{\sigma\in S_{\mathcal K},\ k\in\Theta^\star(\sigma)\\
                    s_k=s}}
 \frac{\log\norm{\Phi_\sigma^{\widehat\Sigma}(s,0)}}{s}.
\end{equation*}
Here $S_{\mathcal K}$ allows arbitrary locally finite switching,
$\Theta^\star(\sigma)$ indexes all positive switching times $s_k$,
and the transition includes the jump at $s_k$. In particular, for
each $s>0$ the supremum in \eqref{eq:switch-time} includes signals
with first switch at $s_1=s$.

For \eqref{eq:flows}, the fast flow in the original coordinates is
$H_p(s)=P_p+\ep^{-s}(I-P_p)$. Suppose mode $p$ has a nonzero
slow space and admits a switch to $q$. With no physical reset, the
coordinate change at this switch is $T_q^{-1}T_p$ in the
notation of Section~\ref{sec:modes}. For $0\ne v\in\im P_p$ we have
$H_p(s)v=v$, so the transition up to and including the first switch satisfies
\[
 \norm{T_q^{-1}H_p(s)T_p}\ge
 c:=\frac{\norm{T_q^{-1}v}}{\norm{T_p^{-1}v}}>0 \qquad(s>0).
\]
Hence $\widetilde\lambda(\widehat\Sigma)
\ge\lim_{s\to\infty}s^{-1}\log c=0$. In defining the fast exponent
in \eqref{eq:fast} we allow all terminal times.

For switched DAEs, Trenn and Wirth~\cite[Proposition 10 and Lemma 11]{TW}
show that $\PP$ is product bounded if and only if the transition set
is bounded at some positive time, and hence at every positive time.
When some $P_p\ne0$, this is equivalent to $\lambda_0\in\R$.
In (8) of that paper the last interval may have length zero. At fixed
$t>0$ we can transfer an arbitrarily small positive duration from the
preceding interval to the last one, so the two conventions give the
same closure in \eqref{eq:words}. For finite $\lambda_0$, their
Remark~12 identifies $\ep^{\lambda_0}$ with the joint spectral radius
of $\Ss_1^0$, and their Theorem~13 gives a Lyapunov seminorm for each
$b>\lambda_0$.

For $S_pE_p^\ee T_p=\diag(I_{\ell_p},-\ee I_{n-\ell_p})$ with the
same $A_p$ as in Section~\ref{sec:modes}, \cite[Lemma 4]{THMS} gives
$\lambda_0\le\liminf_{\ee\downarrow0}\lambda_\ee$ when $\PP$ is
product bounded. The example in \cite[Section V]{THMS} illustrates
the role of the scalar relaxation rate. Its DAE transitions commute,
but the first perturbed generator has entry $(2,3)$ equal to $1/\ee$
on the fast plane. Its restriction to that plane therefore differs
from $-\kappa_1(\ee)I$ for every scalar rate.

When $\lambda_0$ is finite, the identity $\lambda_0=\beta$ also
follows from the spectral formula for impulsive systems in
\cite[Theorem 1]{CDHMS}. In Section~\ref{sec:positive} we identify the
switching term with $\beta$ and bound the contribution of the terminal
flow. In \cite[Remark 6]{CDHMS} a nonidempotent jump produces unbounded
shear. Our direct proof of \eqref{eq:main} also covers infinite DAE
exponents arising from idempotent projections.

\noindent\textbf{Organization.}
In Section~\ref{sec:proof} we derive norm estimates on invariant
quotients to prove Theorem~\ref{thm:main} and \eqref{eq:poly}.
We use convergence at fixed times to determine the joint limits
\eqref{eq:cluster} in Section~\ref{sec:joint}, where we also relate
the exponents to individual signals and uniform decay.
In Section~\ref{sec:shear} we construct a counterexample minimal in
both dimension and number of modes (Proposition~\ref{prop:rank}) and
examine the effect of changing one flow. We then relate the rate of
divergence to the growth of projection products in Section~\ref{sec:scale}
and compare the decision problems for two and three modes in
Section~\ref{sec:decision}. The examples in Section~\ref{sec:zero}
show how $\lambda_\ee$ can approach zero from either side.

\noindent\textbf{Conventions and notation.}
Products act from right to left. We include $I$ as the empty product
and set $M_\ee(0)=1$. We use $F_p(0)=P_p$ only for the right limit
of a single mode.

All invariant spaces and quotients are real. On each quotient we fix
a reference norm, also denoted by $\norm{\cdot}$. Constants in estimates
may depend on the family, the flag and the reference norms.

\section{From periodic products to a uniform estimate}\label{sec:proof}

A single periodic signal gives a lower bound on the limiting exponent.
For an upper bound we must estimate products with arbitrarily many
intervals shorter than $\ee$. We first show how to transfer a norm
estimate from the DAE to each perturbed generator. We then construct
suitable norms on the quotients in \eqref{eq:flag} and estimate the
off-diagonal blocks separately.

\subsection{Positive durations and projection products}\label{sec:positive}
Within each mode the two summands of $G_p^\ee$ commute by
\eqref{eq:support}. The generator acts as $D_p$ on $\im P_p$ and
as $-I/\ee$ on $\ker P_p$. It follows that
\begin{equation}\label{eq:exact}
 F_p^\ee(t)=F_p(t)+\ep^{-t/\ee}(I-P_p)\qquad(t>0).
\end{equation}
Fix $T>0$ and $\Phi\in\Ss_T^0$. Let $\Phi_\ee$ be the perturbed
product with the same modes and durations. Since every duration is
positive, $\Phi_\ee\to\Phi$. Repeating the product gives
$\Phi_\ee^m\in\Ss_{mT}^\ee$ and $\rho(\Phi_\ee)^m\le\norm{\Phi_\ee^m}$.
Hence
\[
 \lambda_\ee\ge T^{-1}\log\rho(\Phi_\ee).
\]
By continuity of the spectral radius, we can take the lower limit
for this fixed product and then the supremum over $T$ and $\Phi$ to obtain
\begin{equation}\label{eq:lower}
 \liminf_{\ee\downarrow0}\lambda_\ee\ge\beta .
\end{equation}
This proves convergence to $+\infty$ when $\beta=+\infty$.
At the other extreme, $\beta=-\infty$ if and only if every $P_p=0$.
Indeed, if $P_p\ne0$, then $F_p(1)$ is invertible on $\im P_p$
and $\beta\ge\log\rho(F_p(1))>-\infty$. If all $P_p=0$, then all
$D_p=0$ and, for $t>0$, $M_0(t)=0$ and $M_\ee(t)=\ep^{-t/\ee}$.

To determine when $\lambda_0=+\infty$, we use the boundedness
criterion of \cite[Proposition 10]{TW}. We give the argument in a
form that also bounds perturbed transitions on short intervals.
Suppose first that $\PP$ is product bounded and define
\begin{equation}\label{eq:PN}
 |x|_*=\sup_W\norm{Wx},
\end{equation}
where $W$ ranges over projection products, including $I$. This norm
is equivalent to the reference norm and satisfies $\norm{P_p}_*\le1$.
With $d=\max_p\norm{D_p}_*$ we claim that for $t>0$,
\begin{equation}\label{eq:local}
 \norm{F_p(t)}_*\le\ep^{dt},\qquad
 \norm{F_p^\ee(t)}_*\le\ep^{dt}.
\end{equation}
Indeed, $\ep^{t(P_p-I)/\ee}=\ep^{-t/\ee}I+(1-\ep^{-t/\ee})P_p$
has norm at most one by convexity. Since $P_p$ commutes with $D_p$,
we can estimate the two exponentials separately. Multiplication gives
$\norm{\Phi}_*\le\ep^{dt}$ for all $\Phi\in\Ss_t^\ee$ and $\ee\ge0$.

Now suppose the projection products are unbounded. Since $\M$ is
finite, there is a mode $p$ for which the products
$W=P_{p_m}\cdots P_{p_1}$ with $p_m=p$ have unbounded norms.
For each such $W$ and each $t>0$ we have
\[
 F_p(t-(m-1)u)F_{p_{m-1}}(u)\cdots F_{p_1}(u)
 \ \longrightarrow\ \ep^{tD_p}W \qquad(u\downarrow0).
\]
For sufficiently small $u>0$ all the durations on the left are
positive and sum to $t$. Thus $M_0(t)\ge\norm{\ep^{tD_p}W}$.
Since $\ep^{tD_p}$ is invertible and $p$ is fixed, $M_0(t)=+\infty$
for every $t>0$. Together with \eqref{eq:local} this proves
\eqref{eq:criterion-full}. The same argument applies on every
quotient satisfying \eqref{eq:support}.

When $\lambda_0\in\R$, we can already deduce $\lambda_0=\beta$ from
\cite[Sections 1.1--2, Theorem 1]{CDHMS}. Choose $a>0$ with $-a<\beta$
and consider the impulsive system with zero minimum dwell time,
generators $L_p=D_p-a(I-P_p)$ and jumps $P_p$ on leaving mode $p$.
The jumps are nonexpansive in the norm \eqref{eq:PN}, so the impulsive
exponent is finite. By the cited formula it is the maximum of
$\max_p\alpha(L_p)$ and the supremum of the logarithms of spectral
radii per unit time evaluated just after jumps.

Each completed interval contributes $P_p\ep^{sL_p}=F_p(s)$, and
consecutive equal modes are allowed. Thus the switching term is
$\beta$. On each nonzero $\im P_p$ we have
$\alpha(L_p|_{\im P_p})=\log\rho(F_p(1))\le\beta$, and on $\ker P_p$
the generator is $-aI$. The impulsive exponent is therefore $\beta$.
Since every DAE product occurs at a jump, $\lambda_0\le\beta$.
The reverse inequality follows by periodic repetition.

\subsection{An estimate for a single generator}
To estimate the perturbed flow over an arbitrary interval of length
$s$, we compare a single Euler step of length $h$ with $F_p(h)$.
The step size depends on the relaxation rate and is independent of $s$.
\begin{lemma}\label{lem:euler}
Suppose a norm $|\cdot|_b$ with induced norm $\norm{\cdot}_b$
satisfies $\norm{F_p(t)}_b\le \ep^{bt}$ for every $p$ and $t>0$,
where $b\in\R$. Set $d_b=\max_p\norm{D_p}_b$ and
$C_b=(d_b^2\ep^{d_b}+b^2\ep^{|b|})/2$.
Then for every $0<h\le1$, $s\ge0$ and $p\in\M$,
\begin{equation}\label{eq:euler}
 \norm{\exp\!\big(s[D_p+h^{-1}(P_p-I)]\big)}_b
 \le \ep^{(b+C_bh)s}.
\end{equation}
\end{lemma}
\begin{proof}
Let $U=P_p+hD_p$. Since $D_p^kP_p=D_p^k$ for $k\ge1$, we have
\[
 \norm{U-F_p(h)}_b
 \le \sum_{k\ge2}\frac{(hd_b)^k}{k!}
 \le \tfrac12 h^2d_b^2\ep^{d_b}.
\]
Combining this estimate with $\norm{F_p(h)}_b\le\ep^{bh}$ and
Taylor's inequality for $\ep^{bh}$ gives $\norm U_b\le 1+bh+C_bh^2$.
The generator in \eqref{eq:euler} is $(U-I)/h$, so
\[
 \norm{\ep^{s(U-I)/h}}_b
  \le\ep^{-s/h}\sum_{k\ge0}\frac{(s/h)^k}{k!}\norm U_b^k
  =\exp\!\left(\frac{s}{h}(\norm U_b-1)\right).
\]
Substituting the bound on $\norm U_b$ proves \eqref{eq:euler}
for every $s\ge0$, including $s<h$.
\end{proof}

For $\lambda_0\in\R$, Lemma~\ref{lem:euler} already yields
$\limsup_{\ee\downarrow0}\lambda_\ee\le\lambda_0$ on the full space.
Indeed, for $b>\lambda_0$ define
\begin{equation}\label{eq:lyap}
 |x|_b=\sup_{t\ge0,\ \Phi\in\Ss_t^0}\ep^{-bt}\norm{\Phi x}.
\end{equation}
The supremum is finite by \eqref{eq:local} on bounded time intervals
and by the definition of $\lambda_0$ for large times. Including $t=0$
ensures $|x|_b\ge\norm{x}$, even on the common kernel of the projectors.
By concatenation, $\norm{F_p(s)}_b\le\ep^{bs}$. We apply
\eqref{eq:euler} with $h=\ee$ on each interval and multiply the
bounds to obtain $\lambda_\ee\le b+C_b\ee$. We first let
$\ee\downarrow0$ and then $b\downarrow\lambda_0$.

When $\beta$ is finite, we will obtain \eqref{eq:euler} at $b=\beta$
on each diagonal block, even if the projection products on the full
space are unbounded.

\subsection{Controlling the diagonal blocks by traces}
A bound on spectral radii alone can leave large off-diagonal entries
undetected. To estimate the diagonal blocks in \eqref{eq:flag}, we
multiply by finitely many fixed DAE products before taking traces.
For a bounded irreducible family over $\mathbb C$ with joint spectral
radius one, Breuillard~\cite[proof of Lemma~4]{Breuillard} uses
Burnside's theorem to span the full matrix algebra by finitely many
words and then bounds products by trace pairings. Under persistent
excitation, Lu~\cite[eq.~(2.8)]{Lu} uses unit-time transitions spanning
the full matrix space. Here the real span of the transitions may be a
proper subalgebra, and we need one estimate for all the irreducible
quotients.

Consider the real linear span
\[
 \A=\spn_{\R}\bigcup_{t\ge0}\Ss_t^0 .
\]
By concatenation, $\A$ is a unital algebra. It is closed by finite
dimensionality. Since $F_p(u)\to P_p$ and $(F_p(u)-P_p)/u\to D_p$
as $u\downarrow0$, first $P_p$ and then $D_p$ belong to $\A$.
Conversely, the power series for $F_p(t)$ shows that it belongs to
the unital algebra generated by the $P_p,D_p$. Thus the two algebras
coincide. In particular, $\A$ acts irreducibly on each $V_j/V_{j-1}$.

Choose a basis $B_1,\ldots,B_q$ of $\A$ consisting of DAE transitions,
with $B_a\in\Ss_{\sigma_a}^0$ and $\sigma_a\ge0$.
\begin{lemma}\label{lem:trace}
There is a constant $K$ such that, for every $X\in\A$,
\begin{equation}\label{eq:tr}
 \max_j\norm{X^{(j)}}\le K\max_{1\le a\le q}|\tr(B_a X)|.
\end{equation}
\end{lemma}
\begin{proof}
Suppose $\tr(B_aX)=0$ for every $a$. By linearity, $\tr(YX)=0$ for
every $Y\in\A$. For each
$k\ge1$ we have $(YX)^{k-1}Y\in\A$, so
\[
 \tr((YX)^k)=\tr\big(((YX)^{k-1}Y)X\big)=0 .
\]
By Newton's identities, the vanishing of the first $n$ power sums
of the eigenvalues implies that the characteristic polynomial of
$YX$ is $z^n$. Thus $YX$ is nilpotent for every $Y\in\A$.

Suppose $v=X^{(j)}u\ne0$. The subspace $\{Y^{(j)}v:Y\in\A\}$
contains $v$ and is invariant under $\A$. By irreducibility it is the
whole quotient, so we can choose $Y\in\A$ with $Y^{(j)}v=u$.
Then $(YX)^{(j)}u=u$, contradicting nilpotence. Hence $X^{(j)}=0$
for all $j$.

The map $X\mapsto(X^{(j)})_j$ factors through
$X\mapsto(\tr(B_aX))_a$. The resulting linear map between finite-dimensional
spaces is bounded, proving \eqref{eq:tr}.
\end{proof}

Suppose $\beta\in\R$. If $t>0$ and $\Phi\in\Ss_t^0$, then
$B_a\Phi\in\Ss_{t+\sigma_a}^0$. By the definition of $\beta$,
\[
 |\tr(B_a\Phi)|
 \le n\rho(B_a\Phi)
 \le n\ep^{\beta(t+\sigma_a)}.
\]
By Lemma~\ref{lem:trace} there is a $K_0\ge1$ such that
\begin{equation}\label{eq:blockbd}
 \norm{\Phi^{(j)}}\le K_0\ep^{\beta t}
 \qquad(t\ge0,\ \Phi\in\Ss_t^0,\ 1\le j\le r).
\end{equation}
For a fixed projection product, we assign duration $u>0$ to each
factor and let $u\downarrow0$ in \eqref{eq:blockbd}. The norm of the
product on each quotient is at most $K_0$. Conversely, if every
$\PP_j$ is product bounded, we can apply \eqref{eq:local} on each
quotient to obtain $\rho(\Phi)=\max_j\rho(\Phi^{(j)})\le\ep^{ct}$
for some common $c$. Together with the all-zero case this proves
\eqref{eq:criterion-block}.

When $\beta$ is finite, \eqref{eq:blockbd} gives
$\lambda_0^{(j)}\le\beta$ for every $j$. For the opposite inequality,
we repeat any $\Phi\in\Ss_t^0$, $t>0$, on each quotient to obtain
\[
 \frac{\log\rho(\Phi)}{t}
 =\max_j\frac{\log\rho(\Phi^{(j)})}{t}
 \le\max_j\lambda_0^{(j)}.
\]
Taking the supremum yields $\beta=\max_j\lambda_0^{(j)}$.
If $\beta=+\infty$, then by \eqref{eq:criterion-block} some $\PP_j$
has unbounded products. On that quotient, \eqref{eq:criterion-full}
gives $\lambda_0^{(j)}=+\infty$.

There is also a test independent of the choice of flag.
For any basis $Y_1,\ldots,Y_q$ of the algebra generated by the $P_p,D_p$
and $I$,
\begin{equation}\label{eq:trace-test}
 \beta<+\infty
 \quad\Longleftrightarrow\quad
 \sup_{W}\max_{a}|\tr(Y_aW)|<\infty ,
\end{equation}
where $W$ ranges over projection products. Indeed, a change of basis
and \eqref{eq:tr} show that bounded traces imply bounded diagonal
blocks. Conversely, the trace is the sum of the traces on those blocks.
To construct a basis, we start with $I$ and adjoin linearly independent
left multiples of the current basis elements by the generators until
the span stabilizes. The supremum in \eqref{eq:trace-test} still ranges
over words of arbitrary length.

\subsection{Products on the full space}
Suppose $\beta\in\R$. We now combine the quotient estimates and
estimate the polynomial factor in \eqref{eq:poly} as a function of
$\ee$ and $t$. On the $j$th quotient define
\[
 |x|_j=\sup_{t\ge0,\ \Phi\in\Ss_t^0}
              \ep^{-\beta t}\norm{\Phi^{(j)}x}.
\]
By \eqref{eq:blockbd} and the inclusion of $I$, this is a norm.
Concatenation gives $\norm{F_p(t)^{(j)}}_j\le\ep^{\beta t}$.
Since \eqref{eq:support} holds on every quotient, we can apply
Lemma~\ref{lem:euler} with $b=\beta$ and $h=\ee$ for $0<\ee\le1$.
Multiplying along a word gives, with a common $c\ge0$,
\begin{equation}\label{eq:diag}
 \norm{\Phi^{(j)}}_j\le\ep^{a_\ee t},\qquad
 a_\ee=\beta+c\ee,\qquad
 \Phi\in\Ss_t^\ee,\quad 0\le\ee\le1 .
\end{equation}
For $\ee=0$ the estimate follows directly from the definition of
$|\cdot|_j$. In a basis adapted to \eqref{eq:flag} we identify each
block with its quotient space and use the maximum of the block norms
as a norm on $\R^n$.

For $0<\ee\le1$ take $L=1$ if $\PP$ is product bounded and
$L=\ee^{-1}$ otherwise. When $\PP$ is product bounded we include
the DAE with $L=1$. In each case there is a constant $H\ge1$
independent of $\ee$ such that
\[
 \norm{\ep^{-a_\ee s}\Phi}\le H
 \qquad(\Phi\in\Ss_s^\ee,\ 0\le s\le 1/L)
\]
in the block norm. For product bounded $\PP$ this follows from
\eqref{eq:local} and equivalence of norms. Otherwise
$\max_p\norm{G_p^\ee}\le C_1/\ee$ and $s\le\ee$.

We split a product of duration $t>0$ into $N=\lceil Lt\rceil$
successive pieces of length at most $1/L$, subdividing intervals
within modes as necessary. Each normalized piece is the sum of
a block diagonal part of norm at most $1$ by \eqref{eq:diag} and
a strictly upper block triangular part of norm at most $H+1$.
A strictly upper part maps $V_j$ into $V_{j-1}$, whereas diagonal
parts preserve the flag. Thus every term with at least $r$ strictly
upper parts vanishes. Expanding in the original order, we obtain
\begin{equation}\label{eq:count}
 \norm{\ep^{-a_\ee t}\Phi}
 \le\sum_{\ell=0}^{r-1}\binom{N}{\ell}(H+1)^\ell
 \le C_2(1+Lt)^{r-1}
\end{equation}
in the block norm. Returning to the reference norm proves
\eqref{eq:poly}. When $\PP$ is product bounded, we can also set
$\ee=0$ in \eqref{eq:count} to obtain
\begin{equation}\label{eq:dae-poly}
 M_0(t)\le C_3(1+t)^{r-1}\ep^{\beta t},
\end{equation}
so $\lambda_0\le\beta$. The reverse inequality follows by periodic
repetition. For fixed $0<\ee\le1$, the polynomial factor in
\eqref{eq:poly} contributes zero to the exponent. We conclude that
$\lambda_\ee\le\beta+C\ee$. Together with \eqref{eq:lower} and the
cases $\beta=\pm\infty$ treated earlier, this completes the proof of
Theorem~\ref{thm:main}.

Definition~7 of \cite{THMS} allows a general scalar relaxation rate.
We can drop the restriction to $1/\ee$ in
\cite[Theorem 12, footnote 3]{THMS} even when rates differ across modes.
\begin{corollary}\label{cor:unequal}
Let $G_p^\ee=D_p+\kappa_p(\ee)(P_p-I)$, where $\kappa_p(\ee)>0$ and
$\min_p\kappa_p(\ee)\to\infty$ as $\ee\downarrow0$. Then
\eqref{eq:main} holds. If $\beta$ is finite, \eqref{eq:poly} holds
for sufficiently small $\ee$ with $1/\min_p\kappa_p(\ee)$ in place of
$\ee$ in the exponential. Here $L=1$ if $\PP$ is product bounded
and $L=\max_p\kappa_p(\ee)$ otherwise.
\end{corollary}
\begin{proof}
In \eqref{eq:exact} the fast factor is now $\ep^{-t\kappa_p(\ee)}$,
so \eqref{eq:lower} still holds. For finite $\beta$, we apply
Lemma~\ref{lem:euler} with $h=1/\kappa_p(\ee)$ in mode $p$. The
largest step size, $1/\min_p\kappa_p(\ee)$, bounds the error term
in \eqref{eq:diag} up to a constant. If the projection products are
unbounded, we use pieces of duration $s\le1/\max_p\kappa_p(\ee)$
in \eqref{eq:count}. Otherwise the convex combination used in
\eqref{eq:local} still has norm at most one. Finally, if every
$P_p=0$, the exponent is $-\min_p\kappa_p(\ee)$.
\end{proof}

\section{The order of the two limits and uniform stability}\label{sec:joint}

In Theorem~\ref{thm:main} we first let $t\to\infty$ and then let
$\ee\downarrow0$. We now reverse the order and ask what limits are
possible when $t$ varies with $\ee$. Throughout this section we allow
the rates of Corollary~\ref{cor:unequal} and write
$h_p=1/\kappa_p(\ee)$ and $h=\max_p h_p$. Thus $h\to0$, and
$h_p=h=\ee$ for \eqref{eq:flows}.

\subsection{Transition matrices on a fixed time interval}
For any fixed word with positive durations, convergence follows from
\eqref{eq:exact}. An interval of length $h_p$, however, leaves a
factor $\ep^{-1}$ on $\ker P_p$. To estimate all products of a given
duration, we compare each perturbed product with an average of DAE
products. Let $K_\ee(t)$ be the closed convex hull of $\Ss_t^\ee$
and let $d_H$ denote Hausdorff distance in the reference norm.

\begin{proposition}\label{prop:fixed}
As $\ee\downarrow0$, $M_\ee(t)\to M_0(t)$ locally uniformly for
$t>0$. If the projection products are unbounded, $M_\ee(t)$ diverges
to $+\infty$ uniformly on compact subintervals of $(0,\infty)$.
If $\PP$ is product bounded, then for $0<a\le t\le T$,
\begin{equation}\label{eq:hull}
 \sup_{\Phi\in\Ss_t^\ee}\dist(\Phi,K_0(t))\le C_{a,T}\sqrt h,\qquad
 d_H(K_\ee(t),K_0(t))\longrightarrow0
\end{equation}
uniformly in $t$ as $h\to0$.
\end{proposition}
\begin{proof}
We first approximate individual DAE products. For the converse
approximation we use a random total duration and then rescale it
to the prescribed time.

\noindent\textbf{Step 1. Approximation of a fixed DAE product.}
Let $t_\ee\to t>0$. For a fixed DAE product at time $t$, we multiply
its durations by $t_\ee/t$ and use the same modes in the perturbed
system. The resulting product tends to the DAE product, since
$\exp(-t_i t_\ee/(t h_{p_i}))\to0$ for every $i$. Hence
\begin{equation}\label{eq:liminffixed}
 \liminf_{\ee\downarrow0} M_\ee(t_\ee)\ge M_0(t).
\end{equation}
If the projection products are unbounded, then $M_0(t)=+\infty$ for
all $t>0$. Uniform divergence follows by taking a convergent
subsequence of any sequence of times in a compact subinterval.
For the rest of the proof suppose $\PP$ is product bounded. Then
$K_\ee(t)$ is compact by \eqref{eq:local}.

\noindent\textbf{Step 2. Rescaling the durations.}
Fix the modes and positive fractions $\theta_i$ with $\sum_i\theta_i=1$.
Let $W(u)$ be the DAE product with durations $\theta_i u$. The
derivative of its $i$th factor is $\theta_i D_{p_i}F_{p_i}(\theta_i u)$.
By the product rule and \eqref{eq:local},
$\norm{W'(u)}_*\le\sum_i\theta_i d\ep^{du}=d\ep^{du}$.
Returning to the reference norm, we obtain
\begin{equation}\label{eq:lipschitz}
 \norm{W(s)-W(t)}\le C d |s-t|\ep^{d\max(s,t)}
 \qquad(s,t>0),
\end{equation}
where $C$ is independent of the word. Rescaling every product in a
convex combination and taking closures gives the same bound for
$d_H(K_0(s),K_0(t))$.

\noindent\textbf{Step 3. Approximation by a Poisson average.}
Fix $\Phi_\ee\in\Ss_t^\ee$ with durations $t_1,\ldots,t_m$. Let
$N_i$ be independent Poisson variables with means $t_i/h_{p_i}$.
For $U_p=P_p+h_pD_p$, the exponential series gives
\[
 \E[U_{p_i}^{N_i}]
 =\exp\big((t_i/h_{p_i})(U_{p_i}-I)\big)=F_{p_i}^\ee(t_i).
\]
By independence we can take the expectation of the product in its
original order, so
\begin{equation}\label{eq:poisson}
 \Phi_\ee=\E\!\left[U_{p_m}^{N_m}\cdots U_{p_1}^{N_1}\right].
\end{equation}
The random duration $Z=\sum_i h_{p_i} N_i$ satisfies
\begin{align*}
 \E Z&=t,\qquad \E(Z-t)^2=\sum_i h_{p_i}t_i\le ht,\\
 \E\ep^{2d Z}
 &=\exp\!\left(\sum_i\frac{t_i}{h_{p_i}}(\ep^{2d h_{p_i}}-1)\right)
 \le \exp(2d\ep^{2d}T)\qquad(h\le1,\ t\le T).
\end{align*}
Since $\norm{U_p}_*\le\ep^{d h_p}$, the expectation in
\eqref{eq:poisson} converges absolutely. For the common rate $1/\ee$,
$Z/\ee$ is Poisson with mean $t/\ee$ for every switching pattern.

We now replace each occurrence of $U_p$ by $F_p(h_p)$, omitting
zero powers. By the series estimate in the proof of Lemma~\ref{lem:euler},
$\norm{U_p-F_p(h_p)}_*\le Ch_p^2$, and both factors have norm at
most $\ep^{dh_p}$. Telescoping the difference of the products and
changing norms once, we bound the error by
\[
 C\ep^{dZ}\sum_i h_{p_i}^2 N_i\le ChZ\ep^{dZ}.
\]
If $Z>0$, the resulting DAE product has duration $Z$. We multiply
its durations by $t/Z$ to obtain $W_t\in\Ss_t^0$. If $Z=0$, the
product is $I$ and we take $W_t$ to be a fixed single-mode DAE
product at time $t$. For $t\ge a$ this event has probability
$\exp(-\sum_i t_i/h_{p_i})\le\ep^{-a/h}$. Since $\E W_t\in K_0(t)$,
we obtain from \eqref{eq:lipschitz} and Cauchy--Schwarz
\begin{equation}\label{eq:poissonbound}
 \begin{aligned}
 \dist(\Phi_\ee,K_0(t))
 &\le\norm{\Phi_\ee-\E W_t}\\
 &\le C_T\big(h\E[Z\ep^{dZ}]
        +\E[|Z-t|\ep^{d Z}]+\ep^{-a/h}\big)
 \le C_{a,T}\sqrt h.
 \end{aligned}
\end{equation}
Here we used $\E Z^2\le t^2+ht$, $\E(Z-t)^2\le ht$ and the
uniform bound on $\E\ep^{2dZ}$ for $t\le T$. By convexity and closure
the same distance bound holds for all of $K_\ee(t)$.

\noindent\textbf{Step 4. Hausdorff convergence.}
For the reverse approximation let $t_\ee\to t>0$ again. By the
construction leading to \eqref{eq:liminffixed}, each element of $\Ss_t^0$
is a limit of elements of $\Ss_{t_\ee}^\ee$. The same holds for finite
convex combinations. Since such combinations are dense in $K_0(t)$,
we can choose a finite net of them to obtain
\[
 \sup_{X\in K_0(t)}\dist(X,K_\ee(t_\ee))\longrightarrow0 .
\]
By \eqref{eq:lipschitz} we may replace $K_0(t)$ by $K_0(t_\ee)$.
Compactness of $[a,T]$ now gives the uniform convergence in
\eqref{eq:hull}. Finally, $M_\ee(t)=\max_{X\in K_\ee(t)}\norm X$,
so the worst norms converge locally uniformly as well.
\end{proof}

The passage to convex hulls is necessary even for orthogonal
projectors. For $P_1=\diag(1,0)$, $P_2=\diag(0,1)$ and $D_i=-P_i$,
we have $\Ss_t^0=\{0,\ep^{-t}P_1,\ep^{-t}P_2\}$ for $t>0$.
With the common rate $1/\ee$,
\[
 F_2^\ee(\ee)F_1^\ee(t-\ee)\longrightarrow
 \ep^{-t-1}P_1\in K_0(t)\setminus\Ss_t^0 .
\]

\subsection{Joint limits}
To pass from convergence at fixed times to \eqref{eq:cluster}, we
first compare $b_\ee(t)$ with its long-time limit. For fixed $\ee>0$,
$M_\ee$ is submultiplicative and bounded on compact intervals. Hence
\begin{equation}\label{eq:sub}
 \lambda_\ee=\lim_{u\to\infty} b_\ee(u)
  =\inf_{u>0} b_\ee(u)\le b_\ee(t)\qquad(t>0).
\end{equation}
Indeed, if $u=mt+v$ and $0\le v<t$, then
\[
 M_\ee(u)\le M_\ee(t)^m\sup_{0\le w\le t}M_\ee(w).
\]
Taking logarithms, dividing by $u$ and letting $u\to\infty$ gives
$\limsup_{u\to\infty}b_\ee(u)\le b_\ee(t)$ for each $t>0$.
The infimum over $t>0$ is also a lower bound for the liminf.
By \eqref{eq:local} the same proof works at $\ee=0$ when $\lambda_0$
is finite. Otherwise $b_0(t)$ is identically $+\infty$ or $-\infty$
for $t>0$.

For finite $\lambda_0$, \eqref{eq:sub} and Proposition~\ref{prop:fixed}
give another proof of the upper bound
\[
 \limsup_{\ee\downarrow0}\lambda_\ee\le\inf_{t>0}b_0(t)=\lambda_0 .
\]

We now fix an arbitrary sequence $\ee_\nu\to0^+$. For every sequence
$t_\nu\to\infty$, \eqref{eq:main} and \eqref{eq:sub} imply
$\liminf_\nu b_{\ee_\nu}(t_\nu)\ge\beta$. This settles the case
$\beta=+\infty$. If all $P_p=0$, then $b_\ee(t)=-1/h$.
If $\PP$ is product bounded and $\beta\in\R$, the matching upper
bound follows from \eqref{eq:poly} and Corollary~\ref{cor:unequal},
since $L=1$.

It remains to treat $\beta\in\R$ and $\lambda_0=+\infty$. To realize
both endpoints along the prescribed sequence, we will choose two
different time horizons. By \eqref{eq:sub} we can choose $T_\nu\ge\nu$ so large
that $b_{\ee_\nu}(T_\nu)\le\lambda_{\ee_\nu}+1/\nu$. Then
$b_{\ee_\nu}(T_\nu)\to\beta$. At each fixed positive integer $m$,
Proposition~\ref{prop:fixed} gives $b_{\ee_\nu}(m)\to+\infty$.
For all sufficiently large $\nu$ we can therefore define
\[
 m_\nu=\max\{m\in\{1,\ldots,\nu\}:b_{\ee_\nu}(m)\ge m\}.
\]
Each fixed $m$ eventually belongs to this set, so $m_\nu\to\infty$
and $b_{\ee_\nu}(m_\nu)\to+\infty$.

To obtain the intermediate values, observe that $b_\ee$ is continuous
on $(0,\infty)$ for each fixed $\ee>0$. Indeed, rescaling the
durations as in \eqref{eq:lipschitz} with $\max_p\norm{G_p^\ee}$ in
place of $d$ shows that $M_\ee$ is locally Lipschitz, and $M_\ee>0$.
For each real $a>\beta$, the intermediate value theorem gives
$t_\nu\in[m_\nu,T_\nu]$ with $b_{\ee_\nu}(t_\nu)=a$ for all large
$\nu$. Since $m_\nu\to\infty$, this proves Theorem~\ref{thm:time},
including its extension to the rates of Corollary~\ref{cor:unequal}.
In particular, the two orders of taking limits give
\[
 \lim_{\ee\downarrow0}\lim_{t\to\infty} b_\ee(t)=\beta,\qquad
 \lim_{t\to\infty}\lim_{\ee\downarrow0} b_\ee(t)=\lambda_0 .
\]

\subsection{The number of switches}
The distinction between $\beta$ and $\lambda_0$ also appears when
we restrict how rapidly the number of switches can grow. Let
$N_\sigma(t)$ count the constant intervals of $\sigma$ on $[0,t)$
after merging adjacent equal modes,
including the initial interval for $t>0$. We also consider a bound
on the number of intervals at a single time horizon. Let
$M_{\ee,m}(t)$ be the supremum of $\norm{\Phi}$ over products
$\Phi\in\Ss_t^\ee$ with at most $m$ intervals. Here we can choose
the signal independently at each $t$.

\begin{proposition}\label{prop:count}
Let $\Phi_\sigma^0(t)$ be the DAE transition matrix for the signal
$\sigma$. Then
\begin{equation}\label{eq:signal}
 \beta=\sup_{\sigma:\ \log N_\sigma(t)=o(t)}
      \limsup_{t\to\infty}\frac{\log\norm{\Phi_\sigma^0(t)}}{t}.
\end{equation}
If the positive integer-valued function $m(t)$ satisfies
\[
 m(t)/t\to\infty,\qquad \log m(t)=o(t),
\]
then for any $\ee(t)\ge0$ tending to zero, including $\ee(t)\equiv0$,
\begin{equation}\label{eq:budget}
 \lim_{t\to\infty}\frac{\log M_{\ee(t),m(t)}(t)}{t}=\beta .
\end{equation}
\end{proposition}
\begin{proof}
Suppose first that $\beta\in\R$. By \eqref{eq:exact} with the
corresponding relaxation rate, all single-mode transitions of length
at most one have a uniform norm bound, even when the projection
products are unbounded. Subdividing each of at most $m$ intervals into
pieces of length at most one requires at most $t+m$ pieces in total.
Applying \eqref{eq:diag} and expanding as in \eqref{eq:count}, we
obtain, for $0\le h\le1$,
\begin{equation}\label{eq:count-uniform}
 M_{\ee,m}(t)\le C(1+t+m)^{r-1}\ep^{(\beta+Ch)t},
\end{equation}
where $h=\max_p1/\kappa_p(\ee)$ for $\ee>0$ and $h=0$ for the DAE.
For $m=N_\sigma(t)$ or $m=m(t)$ under the respective hypotheses,
$\log(1+t+m)=o(t)$. Since $h\to0$, both upper bounds follow.
For $\beta=+\infty$ only the lower bounds remain, and for $\beta=-\infty$
both assertions follow from the all-zero case.

Periodic signals have at most linearly many intervals, so periodic
repetition gives the lower bound in \eqref{eq:signal}. For
\eqref{eq:budget}, fix $\Phi\in\Ss_T^0$ with $\ell$ intervals.
We repeat its modes $j=\lfloor t/T\rfloor$ times, multiplying every
duration by $t/(jT)$ and using $\ee(t)$ throughout. For large $t$ we
have $j\ell\le m(t)$ since $m(t)/t\to\infty$. The product $\Psi_t$
over one period tends to $\Phi$ because $t/(jT)\to1$ and $\ee(t)\to0$.
Consequently,
\[
 M_{\ee(t),m(t)}(t)\ge\norm{\Psi_t^j}\ge\rho(\Psi_t)^j .
\]
Since $j/t\to1/T$, the lower limit of the rate is at least
$T^{-1}\log\rho(\Phi)$. Taking the supremum over $\Phi$ and $T$
proves \eqref{eq:budget}.
\end{proof}

For unbounded projection products, we know that $M_0(t)=+\infty$
at every positive time. The next result shows that one locally finite
signal and one initial vector suffice to attain an infinite upper
growth rate.
\begin{proposition}\label{prop:single}
For every finite family considered here,
\begin{equation}\label{eq:individual}
 \lambda_0=\sup_{\sigma,\ \norm{x}=1}
    \limsup_{t\to\infty}\frac{\log\norm{\Phi_\sigma^0(t)x}}{t}.
\end{equation}
If $\lambda_0=+\infty$, at least one pair $(\sigma,x)$ has infinite
upper rate.
\end{proposition}
\begin{proof}
The definition of $M_0(t)$ gives the upper bound. If $\PP$ is product
bounded, the lower bound follows from \eqref{eq:signal} and
$\beta=\lambda_0$. Indeed, in a fixed basis the matrix norm is
equivalent to the maximum of the norms of the columns, and the upper
limit commutes with a finite maximum.

Suppose now that the projection products are unbounded. We construct
a trajectory in stages. At each stage we need a state of arbitrarily
large norm from which further growth is possible.

\noindent\textbf{Step 1. Growth under projection products.}
Consider the subspace
\[
 B=\{x:\sup_W\norm{Wx}<\infty\},
\]
where $W$ ranges over projection products including $I$.
It is invariant under every projector. Applying the definition to a
basis of $B$, we obtain a common bound $C\ge1$ for the restrictions of
all products to $B$. Hence $B$ is proper. Let $L=\max(1,\max_p\norm{P_p})$.

Given $x\notin B$ and $K>\norm x$, choose $W$ with $\norm{Wx}>CLK$.
If $Wx\notin B$, we keep the whole word. Otherwise let $z$ be the
state just before the first entry into $B$. The entering projector
has norm at most $L$, and the remaining product has norm at most $C$
on $B$. Thus $CLK<\norm{Wx}\le CL\norm z$. In either case we have
a prefix ending outside $B$ with norm greater than $K$. The prefix
is nonempty because $K>\norm x$.

\noindent\textbf{Step 2. Positive durations.}
We assign the prefix sufficiently small positive durations totaling
less than one. By continuity its final DAE state $y$ still satisfies
$y\notin B$ and $\norm y>K$. For the last mode $p$ we have $P_py=y$.
We can extend this mode by some $u\in[1,2]$ with $\ep^{uD_p}y\notin B$.
Indeed, the image of $\ep^{uD_p}y$ in $\R^n/B$ is analytic in $u$
and nonzero at $u=0$, so it cannot vanish throughout $[1,2]$.
The final norm exceeds $cK$, where
$c=(\max_{p,\,1\le u\le2}\norm{\ep^{-uD_p}})^{-1}>0$.

\noindent\textbf{Step 3. Iteration.}
Starting with a unit vector outside $B$, we choose $K$ at stage $j$
larger than both the current norm and $\ep^{j^2}/c$. Each stage uses
finitely many intervals and lasts between one and three time units,
so the resulting signal is locally finite. At the end of stage $j$
the elapsed time is at most $3j$ and the norm exceeds $\ep^{j^2}$.
The upper growth rate is therefore infinite.
\end{proof}

The construction controls the trajectory at the ends of the stages.
It proves a statement about the limsup in \eqref{eq:individual} and
gives no lower bound at intermediate times of the kind required for
exponential instability in \cite[Definition 1]{CDHMS}.

Even when the maximal exponents are finite and equal, the two
growth rates along a prescribed signal can differ. Take
$P_1=\diag(1,0,1)$, $P_2=\diag(0,1,1)$ and $D_i=-P_i-\diag(0,0,1)$.
At the common rate $k=1/\ee\ge1$, the
diagonal entries give $\lambda_0=\lambda_\ee=-1$. Now fix a signal
starting in mode 1 for which the total time $\theta(t)$ spent in this
mode up to $t$ stays bounded. One switch to mode 2 suffices.
After both modes have occurred the DAE matrix is
$\diag(0,0,\ep^{-2t})$. For fixed $k$ the second diagonal entry of
the perturbed matrix is $\ep^{-t-(k-1)\theta(t)}$. Thus along this
signal the DAE rate is $-2$ and the perturbed rate is $-1$ for every
$k\ge1$.

\subsection{A common decay estimate}
We next ask when a single decay estimate holds for all signals and
all sufficiently small parameters. We allow the parameter to vary
from one interval to the next, even within the same mode. Let
$\widehat M_\delta(t)$ be the supremum of the transition norms over
all finite partitions of $[0,t]$, all modes and all choices
$0<\ee_i\le\delta$ on interval $i$, with the rates of
Corollary~\ref{cor:unequal}. Write
$\widehat\lambda_\delta=\limsup_{t\to\infty}t^{-1}\log\widehat M_\delta(t)$.

\begin{corollary}\label{cor:stable}
For every real $b>\lambda_0$ there exist $\delta>0$ and a norm
$|\cdot|$ such that
\[
 |F_p^\ee(t)x|\le\ep^{bt}|x|
 \qquad(p\in\M,\ x\in\R^n,\ t>0,\ 0\le\ee\le\delta).
\]
In the reference norm there is a common $C$ such that
\begin{equation}\label{eq:uniform}
 M_\ee(t)\le\widehat M_\delta(t)\le C\ep^{bt}
 \qquad(t\ge0,\ 0\le\ee\le\delta).
\end{equation}
Conversely, if $M_\ee(t)\le C\ep^{bt}$ for all $t\ge0$ and
$0<\ee\le\delta$, then $\lambda_0\le b$. In particular $\lambda_0<0$
is equivalent to uniform exponential decay for all sufficiently small
perturbations. For every family,
\begin{equation}\label{eq:mixed}
 \lim_{\delta\downarrow0}\widehat\lambda_\delta=\lambda_0 .
\end{equation}
\end{corollary}
\begin{proof}
Fix $\delta>0$. We can approximate any DAE product with positive
durations by taking the same parameter on every interval and letting
it tend to zero. Thus
\[
 M_0(t)\le\sup_{0<\ee\le\delta}M_\ee(t)\le\widehat M_\delta(t).
\]
This proves the converse and yields $\lambda_0\le\widehat\lambda_\delta$,
including the case $\lambda_0=+\infty$.

Now let $\lambda_0<b$ and choose $c$ with $\lambda_0<c<b$.
In the norm \eqref{eq:lyap} with exponent $c$, each DAE factor has
norm at most $\ep^{ct}$. This holds also when every projector is zero.
Since $h(\ee)=\max_p 1/\kappa_p(\ee)\to0$, we can choose $\delta>0$
so that $h(\ee)\le1$ and $c+C_ch(\ee)\le b$ for every $0<\ee\le\delta$.
By Lemma~\ref{lem:euler} the single-mode bound holds in this same norm.
Multiplying over any sequence of modes and parameters and changing
norms once proves \eqref{eq:uniform}. Hence for each $b>\lambda_0$,
$\widehat\lambda_\delta\le b$ for all sufficiently small $\delta$.
Together with the lower bound this proves \eqref{eq:mixed}.
\end{proof}

In \cite[Section II-D]{THMS} the term uniform exponential stability
is reserved for finite negative exponents. The estimate
\eqref{eq:uniform} also covers the degenerate case $\lambda_0=-\infty$.

\section{Unbounded shear and the effect of the flow}\label{sec:shear}

We return to the common relaxation rate $1/\ee$. To see how
$\beta<\lambda_0$ can occur, we construct two projectors whose
products have an unbounded off-diagonal entry and compute the exact
transient growth under relaxation. We then examine the minimum
dimension for such a discrepancy and its dependence on the flows.

We specify each example by pairs $P,D$ satisfying \eqref{eq:support}.
To realize each pair as a pencil and its perturbation with a common
right-hand matrix, we take
\begin{equation}\label{eq:pencil}
 E=P,\qquad A=D+(I-P),\qquad E^\ee=P-\ee(I-P).
\end{equation}
In the splitting $\im P\oplus\ker P$ we have
\[
 E=\diag(I,0),\qquad E^\ee=\diag(I,-\ee I),\qquad A=\diag(D|_{\im P},I).
\]
Thus $sE-A$ is regular with determinant of degree $\rank E$, and
$(E^\ee)^{-1}A=D+\ee^{-1}(P-I)$.
Every mode in the examples has a nonzero algebraic block.
When $D=-P$, we can even choose a common right-hand matrix for
all modes by taking
\begin{equation}\label{eq:commonA}
 E=P,\qquad A=-I,\qquad E^\ee=P+\ee(I-P).
\end{equation}
Indeed, for $D=-P$, reversing the sign of the algebraic equations
in \eqref{eq:pencil} gives \eqref{eq:commonA}.

We will obtain lower bounds by switching rapidly among finitely
many modes. For any convex combination $B=\sum_{i=1}^m a_iG_i^\ee$
of their generators,
\begin{equation}\label{eq:average}
 M_\ee(t)\ge\norm{\ep^{tB}},\qquad
 \lambda_\ee\ge\alpha(B).
\end{equation}
To prove this, fix $\ee,t>0$. One cycle through the modes gives
\[
 \ep^{ta_mG_m^\ee/N}\cdots\ep^{ta_1G_1^\ee/N}
 =I+tB/N+O(N^{-2}).
\]
By comparison with $\exp(tB/N)^N$, the $N$th power of this product
converges to $\ep^{tB}$. After omitting zero weights we have an
admissible product of duration $t$ for each $N$. This proves the
norm bound, and $\rho(\ep^{tB})=\ep^{t\alpha(B)}$ gives the bound
on the exponent.

\subsection{Two modes in dimension three}
We first choose both flows to act as scalar decay on their consistency
spaces. Let $E_{ij}$ denote a matrix unit and take
\begin{equation}\label{eq:pq}
 P=\begin{pmatrix}1&0&0\\0&0&0\\0&0&1\end{pmatrix},\qquad
 Q=\begin{pmatrix}1&1&1\\0&0&-1\\0&0&1\end{pmatrix},\qquad
 D_P=-P,\quad D_Q=-Q .
\end{equation}
Direct multiplication gives $P^2=P$, $Q^2=Q$, $PQ\ne QP$ and
\begin{equation}\label{eq:shear}
 (PQ)^m=P+E_{12}+mE_{13}\qquad(m\ge1).
\end{equation}
For $R\in\{P,Q\}$ the DAE flow is $F_R(t)=\ep^{-t}R$. At any
fixed $t>0$, alternating $Q,P$ for $m$ pairs with all durations equal
to $t/(2m)$ gives the transition $\ep^{-t}(PQ)^m$. Its norm tends to
infinity with $m$, so $M_0(t)=+\infty$. Yet every nonempty projection
product is upper triangular with diagonal $(1,0,1)$, and every
periodic DAE rate is $-1$.

Write $k=1/\ee$. The generators $-kI+(k-1)R$ are upper triangular
with diagonal $(-1,-k,-1)$. For fixed $k$ we apply the expansion
in \eqref{eq:count} on intervals of length at most one, with scalar
diagonal blocks and $a_\ee=-\min(1,k)$. The off-diagonal entries
of all transitions are then bounded by a polynomial of degree at most
two in $t$ times $\exp(-\min(1,k)t)$. Either constant mode attains
this exponential rate. Hence
\begin{equation}\label{eq:counter}
 \lambda_0=+\infty,\qquad
 \lambda_\ee=-\min(1,\ee^{-1}),\qquad
 \lim_{\ee\downarrow0}\lambda_\ee=-1=\beta .
\end{equation}
As we show in Proposition~\ref{prop:rank}, two modes and dimension
three are both minimal for failure of \eqref{eq:question}. Each
perturbed system is exponentially stable. By Corollary~\ref{cor:stable},
however, no negative rate in \eqref{eq:uniform} admits a common
prefactor for all small $\ee>0$.

The same example admits nonnegative binary projectors. Conjugating by
the involution $U(x_1,x_2,x_3)=(x_1+x_2,-x_2,x_3)$ gives
\begin{equation}\label{eq:binary}
 UPU^{-1}=\begin{pmatrix}1&1&0\\0&0&0\\0&0&1\end{pmatrix},\qquad
 UQU^{-1}=\begin{pmatrix}1&0&0\\0&0&1\\0&0&1\end{pmatrix}.
\end{equation}
Their product is $\diag(1,0,1)+E_{13}$. With \eqref{eq:commonA},
similarity preserves the exponents in \eqref{eq:counter}. For
$k\ge1$, the perturbed flow
$\ep^{-kt}I+(\ep^{-t}-\ep^{-kt})R$ is entrywise nonnegative for
either binary projector $R$.

For the DAE in \eqref{eq:pq} we can exhibit a single locally finite
signal with infinite upper growth rate. On $[j-1,j)$ we use
$m_j=\lceil\ep^{j^2}\rceil$ pairs $Q,P$ of equal durations.
Every compact interval contains finitely many switches. By
\eqref{eq:shear}, the solution starting from $e_3$ satisfies
\[
 x(j^-)=\ep^{-j}\left(e_3+\Big(\sum_{i=1}^j m_i\Big)e_1\right).
\]
Thus $j^{-1}\log\norm{x(j^-)}\to+\infty$. Since
$N_\sigma(j)=2\sum_{i=1}^j m_i\ge2\ep^{j^2}$, this signal violates
the interval count restriction in \eqref{eq:signal}.

\subsection{The exact worst norm for the shear}
For \eqref{eq:pq} each fixed $k=1/\ee\ge1$ gives $\lambda_\ee=-1$.
To see how long it takes for $b_\ee(t)$ to approach $-1$, we compute
$M_\ee(t)$ exactly. This quantifies the failure of \eqref{eq:uniform}
by determining the best prefactor $C_\ee$ in
$M_\ee(t)\le C_\ee\ep^{-\gamma t}$ for each fixed $0<\gamma<1$.

\begin{proposition}\label{prop:shear}
Use the infinity norm for the system \eqref{eq:pq}. For $k=1/\ee\ge1$ and
$T=(k-1)t$,
\begin{equation}\label{eq:sheartrans}
 \ep^t M_\ee(t)
 =1+\begin{cases}
       2(1-\ep^{-T}) & 0\le T\le\log 8,\\
       7/4+(T-\log 8)/4 & T\ge\log 8 .
     \end{cases}
\end{equation}
In particular, if $t,k\to\infty$ with
$(\log k)/t\to a\in[0,+\infty]$, then $b_\ee(t)\to-1+a$.
\end{proposition}
\begin{proof}
For $k=1$ both generators are $-I$, so $T=0$ and $\ep^tM_\ee(t)=1$.
For $k>1$ we reduce the problem to a scalar functional and use its
variation to find the maximum over relaxed controls.

\noindent\textbf{Step 1. Reduction to a scalar functional.}
In the time variable $s=(k-1)t$ let $z(s)=\ep^t x(t)$. Write $u=1$
in mode $Q$ and $u=0$ in mode $P$. Then
\[
 z_3'=0,\qquad z_2'=-z_2-uz_3,\qquad z_1'=u(z_2+z_3).
\]
If $\norm{z(0)}_\infty\le1$, then $|z_2(s)|,|z_3(s)|\le1$ for all $s$.
Solving for $z_2$ with $v(s)=\int_0^s\ep^{r-s}u(r)\,\dt r$ gives
\[
 z_2(s)+z_3(s)=\ep^{-s}z_2(0)+(1-v(s))z_3(0).
\]
Since $0\le v(s)\le1$, both coefficients are nonnegative. For each
fixed $u$ the largest possible $|z_1(T)|$ is therefore attained at
$z(0)=(1,1,1)^\top$ and equals $1+J(u)$, where
\[
 J(u)=\int_0^T u(s)(1-w_u(s))\,\dt s,\qquad w_u(s)=v(s)-\ep^{-s}.
\]
Thus $\ep^t M_\ee(t)=1+\sup_u J(u)$, where $u$ ranges over
admissible switching signals. We allow $0\le u\le1$ when maximizing
$J$. The only intermediate value we will need is $1/2$ on a single
interval. By the product argument for \eqref{eq:average}, we can
approximate the transition on this interval by finite alternations.
The relaxed maximum therefore equals the original supremum.

\noindent\textbf{Step 2. Variation of the functional.}
For a candidate $u_*$ define
\[
 g(s)=1-w_{u_*}(s)-\int_s^T\ep^{s-r}u_*(r)\,\dt r,\qquad
 q(s)=\int_0^s\ep^{r-s}(u(r)-u_*(r))\,\dt r.
\]
Since $w_u-w_{u_*}=q$, the quadratic term in $J(u)-J(u_*)$ is
\[
 -\int_0^T (u-u_*)q\,\dt s
 =-\int_0^T (q'+q)q\,\dt s
 =-\tfrac12 q(T)^2-\int_0^T q^2\,\dt s .
\]
Interchanging the order of integration in the linear term gives
\begin{equation}\label{eq:variation}
 J(u)-J(u_*)=\int_0^T g(s)(u-u_*)(s)\,\dt s
       -\tfrac12 q(T)^2-\int_0^T q(s)^2\,\dt s .
\end{equation}
It suffices to choose $u_*$ so that $g(s)(u(s)-u_*(s))\le0$ for all $s$.
There are two cases, according to the length of the scaled interval.

\noindent\textbf{Case 1.} If $T\le\log 8$, we take $u_*=1$. Then
$g(s)=2\ep^{-s}+\ep^{s-T}-1\ge2\sqrt{2\ep^{-T}}-1\ge0$.
Thus \eqref{eq:variation} gives $J(u)\le J(u_*)=2(1-\ep^{-T})$.

\noindent\textbf{Case 2.} If $T>\log 8$, let $a=\log 4$ and
$b=T-\log 2$. We take $u_*=1$ outside $[a,b]$ and $u_*=1/2$ on
$[a,b]$. Since $w_{u_*}'=u_*-w_{u_*}$ and $w_{u_*}(0)=-1$,
$w_{u_*}$ reaches $1/2$ at $a$ and stays there until $b$.
Direct integration gives
\[
 g(s)=\begin{cases}
 \cosh(s-a)-1 & 0\le s<a,\\
 0 & a\le s\le b,\\
 \cosh(s-b)-1 & b<s\le T.
 \end{cases}
\]
Wherever $g>0$ we have $u_*=1$, so the right-hand side of
\eqref{eq:variation} is again nonpositive. The three intervals
contribute $3/2$, $(b-a)/4$ and $1/4$ to $J(u_*)$, respectively.
This proves \eqref{eq:sheartrans} in both cases.

As $t,k\to\infty$, we have $\log(\ep^t M_\ee(t))=\log k+\log t+O(1)$.
Dividing by $t$ gives the asserted rate.
\end{proof}

As in Proposition~\ref{prop:shear}, we use the induced infinity norm
in the original coordinates of \eqref{eq:pq}.
For $k>1$ there is a switching signal attaining $M_\ee(t)$ if and
only if $T\le\log 8$. In this range the constant mode $Q$ suffices.
Indeed, the linear term in \eqref{eq:variation} is nonpositive in
both cases, so every relaxed maximizer satisfies
$\int_0^T q(s)^2\,\dt s=0$. By continuity $q\equiv0$, and hence
$u-u_*=q'+q=0$ almost everywhere. For $T>\log 8$, no binary control
can agree almost everywhere with $u_*$ since $u_*=1/2$ on an interval
of positive length.

By \eqref{eq:sheartrans}, $\ep^tM_\ee(t)=(k-1)t/4+O(1)$ uniformly
for $t\ge0$ and $k\ge1$. For fixed $0<\gamma<1$, maximizing
$t\ep^{-(1-\gamma)t}$ gives
\[
 C_\ee=\sup_{t\ge0}\ep^{\gamma t}M_\ee(t)
      =\frac{k-1}{4\ep(1-\gamma)}+O(1)\qquad(k\to\infty).
\]

A bound on the number of intervals also limits the effect of the
shear. In the same norm, for $m\ge1$ an integer, $k\ge1$ and
$T=(k-1)t$, we have
\begin{equation}\label{eq:budget-shear}
 c(1+\min\{m,T\})\le \ep^t M_{\ee,m}(t)
 \le 1+2\min\{m,T\}
\end{equation}
with $c=1/16$. Indeed, $-1\le w_u\le1$. A $Q$-interval of
scaled length $\ell$ starting at $w_u=w$ contributes
$(1-w)(1-\ep^{-\ell})\le2\min\{1,\ell\}$ to $J$. Summing over
the $Q$-intervals gives the upper bound.

For $\min\{m,T\}\ge2$, we use $\lfloor\min\{m,T\}/2\rfloor$ pairs
$P,Q$ of equal interval lengths. Each interval lasts at least one
scaled time unit. Each $P$-interval ends with $w_u\le\ep^{-1}$,
so the next $Q$-interval contributes at least $(1-\ep^{-1})^2>1/4$.
Since there are at least $\min\{m,T\}/4$ pairs, we obtain the lower
bound. If $\min\{m,T\}<2$, mode $P$ alone suffices.

Consequently, if $t,k\to\infty$, $(\log m)/t\to a$ and
$(\log k)/t\to b$ with $a,b\in[0,+\infty]$, then
\[
 \frac{\log M_{\ee,m}(t)}{t}\longrightarrow -1+\min\{a,b\},
 \qquad b_\ee(t)\longrightarrow -1+b .
\]
For instance, $k=\ep^{2t}$ and $m=\lceil\ep^t\rceil$ give limits
$0$ and $1$ by \eqref{eq:budget-shear} and \eqref{eq:sheartrans},
respectively. By \eqref{eq:counter}, $\lambda_\ee=-1$ at each
of these parameter values.

\subsection{The same perturbed exponents with a stable DAE}
We now compare \eqref{eq:pq} with an exponentially stable DAE of
the same dimension and projector ranks. The two systems have the
same function $\ee\mapsto\lambda_\ee$. For the second system we use
\eqref{eq:commonA} with
\begin{equation}\label{eq:bounded}
 \widehat P=\begin{pmatrix}1&1&0\\0&0&0\\0&0&1\end{pmatrix},\qquad
 \widehat Q=\begin{pmatrix}0&0&0\\-1&1&0\\0&0&1\end{pmatrix}.
\end{equation}
These projectors do not commute. Both have induced $1$-norm one,
and both complements have induced infinity norm one. For either
projector $R$ we have
\[
 F_R^\ee(t)=\ep^{-kt}I+(\ep^{-t}-\ep^{-kt})R
 =\ep^{-t}I+(\ep^{-kt}-\ep^{-t})(I-R).
\]
For $k\ge1$ the first expression has $1$-norm at most $\ep^{-t}$.
For $k\le1$ the second has infinity norm at most $\ep^{-kt}$.
A constant mode attains the corresponding bound on the range or
the kernel. For the DAE, $\ep^{-t}R$ has $1$-norm $\ep^{-t}$.
Thus $\lambda_\ee=-\min(1,k)$ as in \eqref{eq:counter}, whereas
$\lambda_0=-1$. For $k\ge1$ the decay estimate in the $1$-norm
has prefactor one.

There is no inner product norm in which both projectors in
\eqref{eq:bounded} are nonexpansive. Indeed, if a projector is
nonexpansive in an inner product norm, then $\norm v\le\norm{v+sw}$
for every $v$ in the range, $w$ in the kernel and $s\in\R$. Thus the range and
kernel are orthogonal. For a positive definite Gram matrix $H$,
the two orthogonality conditions
would imply $H_{12}=H_{11}$ and $H_{12}=-H_{22}$, respectively,
a contradiction.

\subsection{A dimension restriction}
For both \eqref{eq:pq} and \eqref{eq:bounded}, every projection
product has spectral radius at most one. Only the first family
has unbounded products, as seen in \eqref{eq:shear}. We show that
a discrepancy as in \eqref{eq:counter} requires a proper projector
of rank at least two. We use the path representation of rank-one
products in \cite[Lemma 2.1 and Theorem 2.2]{AP}.

\begin{proposition}\label{prop:rank}
If every projector other than $I$ has rank at most one, then
$\lim_{\ee\downarrow0}\lambda_\ee=\lambda_0$ in the extended real line.
Consequently \eqref{eq:pq} is minimal in both the number of modes and
the state dimension for failure of equality.
\end{proposition}
\begin{proof}
Suppose $\beta<+\infty$. We first observe that $\rho(W)\le1$ for
every projection product $W$, regardless of the ranks. Indeed, if
$\beta\in\R$, replacing each of the $m$ factors of $W$ by the
corresponding DAE transition of duration $u>0$ gives a product of
spectral radius at most $\ep^{\beta mu}$. Letting $u\downarrow0$
proves the claim. If $\beta=-\infty$, all the projectors are zero.

We may omit identity factors and ignore products containing zero.
Under the rank hypothesis each remaining projector has the form
$P_i=v_i\ell_i$, where $\ell_i$ is a row and $\ell_iv_i=1$. Thus
\[
 P_{i_m}\cdots P_{i_1}
  =v_{i_m}\left(\prod_{a=1}^{m-1}\ell_{i_{a+1}}v_{i_a}\right)\ell_{i_1}.
\]
If $i_b=i_a$ with $b>a$, the scalar factor along this cycle satisfies
\[
 \left|\prod_{j=a}^{b-1}\ell_{i_{j+1}}v_{i_j}\right|
 =\rho(P_{i_{b-1}}\cdots P_{i_a})\le1 .
\]
Deleting the cycle preserves the endpoints and cannot decrease the
norm of the product. Repeating this deletion leaves a path with
distinct vertices. Since there are only finitely many such paths,
$\PP$ is product bounded, and Theorem~\ref{thm:main} gives equality.

If $\beta=+\infty$, equality follows directly from the same theorem.
Finally, in dimension at most two every proper projector has rank
at most one, and a single projector is always product bounded.
\end{proof}

\subsection{The same projectors with a return to the third coordinate}
The shear in \eqref{eq:shear} transfers the third coordinate to the
first. We now allow the flow to transfer the first coordinate back
to the third. Keeping $P,Q$ in \eqref{eq:pq}, we change only $D_P$,
replacing it by $-P+E_{31}$. Then $F_P(t)=\ep^{-t}(P+tE_{31})$, and
for every $t>0$,
\begin{equation}\label{eq:return}
 \tr\!\left(F_P(t)(PQ)^m\right)=\ep^{-t}(2+tm).
\end{equation}
For fixed $m$, the matrix $F_P(t)(PQ)^m$ is the limit of admissible
products of duration $t+2mu$ as the first $2m$ intervals, each of
length $u$, shrink to zero. Since $\rho(X)\ge|\tr X|/3$, we obtain
from \eqref{eq:return} by letting $u\downarrow0$ that
\[
 \beta\ge \frac1t\log\!\left(\frac{\ep^{-t}(2+tm)}{3}\right).
\]
Now $m\to\infty$ gives $\beta=+\infty$, and by Theorem~\ref{thm:main},
$\lambda_0=\beta=\lim_{\ee\downarrow0}\lambda_\ee=+\infty$.

We can bound the rate of divergence directly. Let $a=k-1>0$ and
let $\bar B$ be the mean of the two new generators. Then
\[
 \det(sI-(\bar B+I))=s^3+as^2-as/4-a^2/8 .
\]
At $s=\sqrt{a/8}$ this polynomial equals $-a\sqrt{a/8}/8<0$, so it
has a real root greater than $\sqrt{a/8}$. By \eqref{eq:average}
we obtain the lower bound in
\begin{equation}\label{eq:divrate}
 -1+\sqrt{a/8}\le\lambda_\ee\le-1+\sqrt{2a}.
\end{equation}
For the upper bound let $\nu=\sqrt{2a}$ and
$y=\ep^t(x_1/\nu,x_2,x_3)^\top$. The generators for $y$ are
\[
 B_P=\begin{pmatrix}0&0&0\\0&-a&0\\\nu&0&0\end{pmatrix},
 \qquad
 B_Q=\begin{pmatrix}0&\nu/2&\nu/2\\0&-a&-a\\0&0&0\end{pmatrix}.
\]
Let $B=(b_{ij})$ be the generator active immediately to the right
of the time under consideration. For $y\ne0$ let
$I(y)=\{i:|y_i|=\norm y_\infty\}$. Taking the upper right derivative
of the maximum over the coordinates gives
\[
 \begin{aligned}
 D^+\norm y_\infty
   &=\max_{i\in I(y)}\operatorname{sgn}(y_i)(By)_i\\
   &\le\max_i\Big(b_{ii}+\sum_{j\ne i}|b_{ij}|\Big)\norm y_\infty
   \le \nu\norm y_\infty .
 \end{aligned}
\]
At zero the solution stays zero. Integrating on successive intervals
gives $\norm{y(t)}_\infty\le\ep^{\nu t}\norm{y(0)}_\infty$.
For fixed $k$, undoing the coordinate scaling and the factor $\ep^t$
gives the upper bound in \eqref{eq:divrate}.

\subsection{Which flows can give a discrepancy for fixed projectors?}
As we saw after \eqref{eq:return}, changing one flow raised $\beta$
to $+\infty$ while $\lambda_0$ remained infinite. To understand when
this can happen, we fix the projectors and vary the flows in the real
vector space
\[
 \mathcal D=\{(D_p)_{p\in\M}: P_pD_p=D_pP_p=D_p\text{ for all }p\}.
\]
A tuple $D\in\mathcal D$ is \emph{exceptional} if
$\lim_{\ee\downarrow0}\lambda_\ee\ne\lambda_0$. Every tuple has a
pencil realization by \eqref{eq:pencil}. We characterize the projectors
for which exceptional tuples exist and show how to leave the exceptional
set by changing a single flow.

\begin{proposition}\label{prop:flows}
The exceptional set is nonempty if and only if the projection products
are unbounded and every such product $W$ satisfies $\rho(W)\le1$.
In this case it is a proper real algebraic subset of $\mathcal D$.

Suppose the exceptional set is nonempty. Let $\mathcal J\subseteq\M$
be minimal under inclusion among the sets of modes with unbounded
projection products. For each $p\in\mathcal J$ there exist a nonzero
linear functional $\varphi_p$ of $D_p$ alone and a rank-one matrix
$R_p=P_pR_pP_p$ with $R_p^2=0$, both independent of the flow tuple.
Every exceptional $D$ satisfies $\varphi_p(D_p)=0$. For every such
$D$ and every real $\delta\ne0$, replacing only $D_p$ by
$D_p+\delta R_p$ gives
$\beta=\lim_{\ee\downarrow0}\lambda_\ee=\lambda_0=+\infty$.
\end{proposition}

\begin{proof}
We first determine when exceptional flows exist and describe them
by polynomial equations. To prove properness we construct the
functionals $\varphi_p$ and the perturbations $R_p$.

\noindent\textbf{Step 1. Existence of exceptional flows.}
Necessity follows from Theorem~\ref{thm:main} and the short-duration
argument in Proposition~\ref{prop:rank}. Conversely, suppose the
projection products are unbounded and $\rho(W)\le1$ for every such
product. With $D_p=-P_p$ for all $p$, each nonempty DAE product
has the form $\ep^{-t}W$. Thus $\beta\le-1$, with equality by a
constant mode with nonzero projector, whereas $\lambda_0=+\infty$.

\noindent\textbf{Step 2. Polynomial equations for the flows.}
Fix projectors satisfying these two conditions and let
\[
 \mathcal U=\{Y\in\R^{n\times n}:\sup_W|\tr(YW)|<\infty\}.
\]
The subspace $\mathcal U$ depends only on the projectors. By
\eqref{eq:trace-test}, a tuple is exceptional if and only if every
word in the $P_p,D_p$ belongs to $\mathcal U$. It suffices to test
words of length at most $n^2-1$. Indeed, the span of words of length
at most $\ell$ has dimension one at $\ell=0$ and grows strictly
until it stabilizes. Equality of successive spans implies invariance
under left multiplication by every generator. Since the ambient space
has dimension $n^2$, these finitely many words span the algebra.
The entries of each word are polynomial in the flow entries, and
membership in $\mathcal U$ is given by linear equations. Thus the
exceptional set is algebraic. The argument does not require a procedure
for computing $\mathcal U$ from the projectors.

\noindent\textbf{Step 3. A rank-one change to one flow.}
Fix $p\in\mathcal J$. By minimality, products over
$\mathcal J\setminus\{p\}$ are bounded. In a word over $\mathcal J$
containing $p$, the factors before the first and after the last
occurrence of $p$ therefore form two uniformly bounded products.
It follows that the middle products, beginning and ending with
$P_p$, have unbounded norms. By compactness we can choose a sequence
$W_i$ of such products with $\norm{W_i}\to\infty$ and
\[
 W_i/\norm{W_i}\longrightarrow H_p,\qquad
 P_pH_pP_p=H_p,\qquad \norm{H_p}=1 .
\]
Since $\rho(W_i)\le1$, we have $\rho(H_p)=0$, so $H_p$ is nilpotent.
By \eqref{eq:trace-test} the numerators $\tr(D_pW_i)$ are bounded for
each exceptional tuple. Hence
\[
 \varphi_p(D_p):=\tr(D_pH_p)=\lim_{i\to\infty}\frac{\tr(D_pW_i)}{\norm{W_i}}=0 .
\]
Choose $u\in\im P_p$ with $v=H_pu\ne0$. Since $H_p$ is nilpotent,
$u,v$ are independent. We can therefore choose a row $\ell$ with
$\ell u=0$ and $\ell v=1$. Then $R_p=u\ell P_p$ has rank one and
satisfies
\[
 R_p^2=0,\qquad P_pR_pP_p=R_p,\qquad
 \tr(R_pH_p)=\ell P_pH_pu=1 .
\]
Thus $\varphi_p$ is nonzero and $\varphi_p(D_p+\delta R_p)=\delta$
for every exceptional $D$. For $\delta\ne0$ the changed tuple belongs
to $\mathcal D$ and is outside the exceptional set, proving properness.
Since $\lambda_0=+\infty$ by \eqref{eq:criterion-full},
Theorem~\ref{thm:main} gives the claimed infinite limit.
\end{proof}

For each $p\in\mathcal J$, the independent vectors $u,H_pu\in\im P_p$
show that $\rank P_p\ge2$. Minimality excludes $P_p=I$, since we can
delete identity factors without changing any product. A single projector
is product bounded, so $|\mathcal J|\ge2$. The nonzero functionals
$\varphi_p$ act on distinct coordinates of $\mathcal D$ and hence are
linearly independent. Thus the exceptional set lies in a linear subspace
of codimension $|\mathcal J|$. At $D_p=-P_p$ the rank-one change even
preserves the eigenvalues of the individual slow flows, since $R_p^2=0$.

\section{Growth on the fast time scale}\label{sec:scale}

In \eqref{eq:divrate} the exponent diverges more slowly than the
relaxation rate $1/\ee$. We now determine when $\lambda_\ee$ grows
on the scale $1/\ee$. For slower growth we derive an upper bound
from the growth of projection products and give examples attaining it.

\subsection{A spectral test and a polynomial bound}
Let $\mu$ be the maximal Lyapunov exponent of the switched ODE with
generators $P_p-I$ under arbitrary switching. We assume that some
$P_p\ne0$, so $\mu\ge0$ by considering a constant mode. When $0<\ell_p<n$
for every $p$, the limit in \eqref{eq:fast} also follows from
\cite[Proposition 1]{HCDMS} with identity resets. The limiting fast
generators there are $P_p-I$ and $\max\{0,\mu\}=\mu$. We prove the
limit together with a test for positivity and a bound when $\mu=0$.

\begin{proposition}\label{prop:fast}
Suppose some $P_p\ne0$. For the common rate $1/\ee$,
\begin{equation}\label{eq:fast}
 \lim_{\ee\downarrow0}\ee\lambda_\ee=\mu,\qquad
 \mu>0\ \Longleftrightarrow\
 \rho(W)>1\text{ for some projection product }W.
\end{equation}
If every projection product $W$ has $\rho(W)\le1$, then there exist
$C>0$ and an integer $d\ge0$ such that
\begin{equation}\label{eq:word-poly}
 \norm{P_{p_m}\cdots P_{p_1}}\le C(1+m)^d
 \qquad\text{for every word of length }m.
\end{equation}
For every such $d$ there exists $C'>0$ with
\begin{equation}\label{eq:scale}
 \lambda_\ee\le C'\ee^{-d/(d+1)}
 \qquad\text{for all sufficiently small }\ee>0.
\end{equation}
\end{proposition}
\begin{proof}
We first pass to the fast time scale. We then relate growth on this
scale to the spectral radii of projection products and estimate the
effect of the flow matrices when $\mu=0$.

\noindent\textbf{Step 1. Convergence on the fast time scale.}
In time $s=t/\ee$ the generators are $P_p-I+\ee D_p$, with exponent
$\ee\lambda_\ee$. Write $H_\ee(s)=M_\ee(\ee s)$ and let $M_f(s)$
denote the worst norm for $P_p-I$. Put $D=\max_p\norm{D_p}$ and let
$B$ bound the norms of the rescaled generators for $0\le\ee\le1$.
For each signal, we compare the transitions generated by $P_p-I+\ee D_p$
and $P_p-I$. By variation of constants the norm of their difference
is at most $\ee D s\ep^{Bs}$. Thus
$H_\ee(s)\to M_f(s)$ at every fixed $s>0$. As in \eqref{eq:sub},
\[
 \limsup_{\ee\downarrow0}\ee\lambda_\ee
 \le \inf_{s>0}\frac{\log M_f(s)}{s}=\mu .
\]
By Theorem~\ref{thm:main} applied with identity projectors and flow
matrices $P_p-I$, the supremum of the periodic rates of this ODE is
$\mu$. Repeating fixed products as in \eqref{eq:lower} gives the
matching lower bound.

\noindent\textbf{Step 2. Spectral radii and polynomial growth.}
If $\rho(W)>1$ for some projection product, we replace each factor
$P_p$ by $\exp(s(P_p-I))$. As $s\to\infty$ the product tends to $W$,
so its spectral radius exceeds one for some finite $s$. Periodic
repetition gives $\mu>0$.

Now suppose $\rho(W)\le1$ for every projection product $W$. We apply
Lemma~\ref{lem:trace} with zero flow matrices and a flag for the
projectors alone. Each $B_a$ is a projection product or $I$, so
$|\tr(B_aW)|\le n$. Hence the products on each diagonal block are
bounded. On each quotient the projectors are nonexpansive in the
norm \eqref{eq:PN}. Expanding as in \eqref{eq:count}, now with $m$
individual projectors, proves \eqref{eq:word-poly} with $d$ one
less than the length of this flag.

For any $d$ satisfying \eqref{eq:word-poly}, we use the Poisson
representation \eqref{eq:poisson} with $U_p=P_p$ and unit rates to obtain
\[
 M_f(s)\le C\E[(1+N)^d]\le C_0(1+s)^d,\qquad
 N\ \text{Poisson of mean }s .
\]
Indeed, the falling factorials of $N$ have expectations equal to the
corresponding powers of $s$. Expanding $(1+N)^d$ in these factorials
gives the stated bound. Thus $\mu\le0$ and hence $\mu=0$.

\noindent\textbf{Step 3. Effect of the flow matrices.}
Applying variation of constants along each signal and taking suprema
gives
\[
 H_\ee(s)\le M_f(s)+\ee D\int_0^s M_f(s-u)H_\ee(u)\,\dt u .
\]
For $0<\delta\le1$, let
$L_T=\sup_{0\le s\le T}\ep^{-\delta s}H_\ee(s)<\infty$.
Multiplying by $\ep^{-\delta s}$ and taking the supremum gives
\[
 L_T\le C_1\delta^{-d}+\ee D C_2\delta^{-(d+1)}L_T,
\]
where we have used the estimates
\[
 \sup_{s\ge0}\ep^{-\delta s}(1+s)^d\le \frac{C_1}{C_0}\delta^{-d},\qquad
 \int_0^\infty\ep^{-\delta s}(1+s)^d\,\dt s
 \le \frac{C_2}{C_0}\delta^{-(d+1)}.
\]
We choose $A>0$ with
$D C_2 A^{-(d+1)}\le1/2$ and set $\delta=A\ee^{1/(d+1)}$.
For sufficiently small $\ee$, we have $\delta\le1$ and
$L_T\le2C_1\delta^{-d}$ independently of $T$. Thus
$\ee\lambda_\ee\le\delta$, proving \eqref{eq:scale}.
\end{proof}

For comparison, let $\mathcal C$ be a compact family of $n\times n$
matrices with joint spectral radius $\rho_*>0$. The classical bound
for products of length $m$ is $O(m^{n-1}\rho_*^m)$
\cite[Lemma~5]{EW}. If a maximal invariant flag for $\mathcal C$ has
$h$ successive quotients and $B$ is the operator norm unit ball, the
joint spectral radius of $\mathcal C+\delta B$ is at most
$\rho_*+K\delta^{1/h}$ for some $K$ and all sufficiently small $\delta>0$
\cite[Proposition~13]{EW}. In \eqref{eq:scale} we can use any degree
$d$ satisfying \eqref{eq:word-poly}. In particular, for a product
bounded family of projectors we can take $d=0$ regardless of the
flag length.

For a common scalar decay rate $a>0$, we can compute the exponent
directly. If $D_p=-aP_p$ for all $p$ and $k=1/\ee\ge a$, then
\[
 G_p^\ee=-aI+(k-a)(P_p-I),\qquad
 \lambda_\ee=-a+(k-a)\mu .
\]
For $k>a$ this follows by rescaling time, and for $k=a$ all
generators are $-aI$. In particular, for every projector family
admitting a discrepancy in Proposition~\ref{prop:flows}, these scalar
flows give $\lambda_\ee=-a$ throughout this range.

\subsection{Sharpness for every positive degree}
Two modes suffice to attain the order of growth in \eqref{eq:scale}
for every integer $d\ge1$. Let $m=d+1$ and let $N$ be the $m\times m$
matrix with ones on the superdiagonal and zeros elsewhere. With
$C=I+N$ and $E=e_me_1^\top$, we take
\begin{equation}\label{eq:chain}
 \begin{aligned}
 P&=\begin{pmatrix}I&0\\0&0\end{pmatrix},&
 Q&=\begin{pmatrix}C&I-C\\ C&I-C\end{pmatrix},\\
 D_P&=-P+\diag(E,0),&D_Q&=-Q .
 \end{aligned}
\end{equation}
These matrices satisfy \eqref{eq:support}. For $\ell\ge1$,
\[
 (PQ)^\ell=\begin{pmatrix}C^\ell&C^{\ell-1}(I-C)\\0&0\end{pmatrix}.
\]
In the binomial expansion of $C^\ell$, the last possible term is
$\binom{\ell}{d}N^d$ since $N^{d+1}=0$ and $N^d\ne0$. Every word
alternates after we delete adjacent repeats, so \eqref{eq:word-poly}
holds with degree $d$. The powers of $PQ$ exclude any smaller degree.

For a matching lower bound, let $a=\ee^{-1}-1>0$ and $\eta=1/a$.
Writing the original state as $(x,y)$, we pass to
$X=\ep^t x$, $Z=\ep^t(x-y)$ and $s=at$. The mean of the two
generators in these variables is
\[
 B=\frac12\begin{pmatrix}\eta E&N\\ I+\eta E&-2I\end{pmatrix}.
\]
To bound the growth of this average, let $\theta$ be the unique
positive root of
\[
 \theta^m(1+\theta)^{m-1}=\frac{\eta}{2\cdot4^{m-1}} .
\]
We choose $X_1=1$, $X_{i+1}=4\theta(1+\theta)X_i$ for $i<m$ and
$Z=X/(2(1+\theta))$. The defining equation for $\theta$ gives
$\theta X_m=\eta X_1/2$. Thus for $v=(X,Z)$ we have $Bv\ge\theta v$
componentwise. Since $I+B$ is entrywise nonnegative, iteration gives
$(I+B)^jv\ge(1+\theta)^jv$ for every $j\ge0$. By the exponential
series, $\ep^{sB}v\ge\ep^{s\theta}v$. Returning to the original
coordinates and applying \eqref{eq:average} gives
$\lambda_\ee\ge-1+a\theta$. As $\eta\to0$ we have
$\theta/\eta^{1/m}\to(2\cdot4^{m-1})^{-1/m}$, so $a\theta$ has order
$\ee^{-d/(d+1)}$. This proves sharpness in \eqref{eq:scale}.
In particular, $\lambda_\ee\to+\infty$ although every projection
product has spectral radius at most one.

\section{Deciding equality for two and three modes}\label{sec:decision}

In both \eqref{eq:pq} and \eqref{eq:chain}, the projection products
are unbounded but grow at most polynomially in word length. In these
examples the limit equals $\lambda_0$ precisely when the flows give
rise to unbounded periodic rates. We give a finite test for
any two modes. For three modes, equality is undecidable for rational
data of variable dimension, even with scalar flows on the consistency
spaces.

For rational pencils we can compute the matrices in \eqref{eq:support}
by elimination. In one mode let the columns of $X$ and $Y$ be bases of
$\{x:Ax\in\im E\}$ and $\ker E$, respectively. In the quasi-Weierstrass
form of Section~\ref{sec:intro} these spaces are complementary.
Conversely, if they are complementary, the columns of $EX$ span
$\im E$ and those of $AY$ are independent modulo $\im E$. Indeed,
if $AYv\in\im E$, then $Yv$ belongs to both spaces, so $Yv=0$ and
$v=0$. Thus $T=[X\ Y]$ and $S=[EX\ AY]^{-1}$ give the stated form,
with $\deg\det(sE-A)=\rank E$. Choosing rational bases gives rational
projectors and flow matrices.

\subsection{A finite test for two modes}
For two projectors $P,Q$ every product reduces to an alternating
one. We therefore study the powers of $T=PQ$. Let $Y_1,\ldots,Y_q$
be a real basis of the algebra $\A$ generated by $I,P,Q,D_P,D_Q$.
To test power boundedness without computing Jordan chains, we define
\begin{equation}\label{eq:polytest}
 \begin{aligned}
 p(z)&=\det(zI-T),& p^*(z)&=z^n p(1/z),\\
 g&=\gcd(p,p^*),& f&=p/\gcd(g,g'),\qquad N=f(T).
 \end{aligned}
\end{equation}
We use monic greatest common divisors. When $\rho(T)\le1$, the
polynomial $f$ has the same roots as $p$, with the multiplicity
of each root on the unit circle reduced to one. The next criterion
tests for a discrepancy using $N$ and traces in $\A$.

\begin{proposition}\label{prop:two}
For two modes, $\lim_{\ee\downarrow0}\lambda_\ee\ne\lambda_0$
holds if and only if
\begin{equation}\label{eq:two}
 \rho(T)\le1,\qquad N\ne0,\qquad
 \tr(Y_a N)=0\quad (1\le a\le q).
\end{equation}
For rational data these conditions can be decided by rational arithmetic.
If $\rho(T)\le1$, the least nonnegative integer $d$ in
\eqref{eq:word-poly} is the least $d$ with $N^{d+1}=0$.
\end{proposition}
\begin{proof}
We reduce the problem to powers of $T$, use $f$ to test their
boundedness on the full space and on each quotient, and then give
the rational arithmetic test.

\noindent\textbf{Step 1. Alternating products.}
After deleting adjacent repeats, every nonempty word has one of the forms
\[
 T^m,\qquad T^mP,\qquad QT^m,\qquad QT^mP\qquad(m\ge0).
\]
Thus $\{P,Q\}$ is product bounded if and only if $T$ is power
bounded, and the same equivalence holds on each quotient. If
$\rho(T)>1$, then $\rho(T^{(j)})>1$ on some diagonal block. Its powers
are unbounded, so by Theorem~\ref{thm:main},
$\lambda_0=\beta=\lim_{\ee\downarrow0}\lambda_\ee=+\infty$.
In this case \eqref{eq:question} holds and the first condition of
\eqref{eq:two} fails.

\noindent\textbf{Step 2. Multiplicities on the unit circle.}
Assume $\rho(T)\le1$. The roots of $p^*$ are the reciprocals of the
nonzero roots of $p$, counted with multiplicities. Thus $p^*$ has
no root in the open unit disk. For a root on the unit circle
the reciprocal is its complex conjugate, which has the same multiplicity
since $p$ is real. Thus $g$ contains exactly the unit-circle roots of
$p$ with their full multiplicities. In $f$ these roots are simple,
and the roots in the open unit disk retain their full multiplicities.
By the Jordan form, $T$ is power bounded if and only if every
unit-circle eigenvalue is semisimple, or equivalently $f(T)=0$.

More precisely, on a Jordan block $J$ of size $\ell$ at a unit-circle
root $\xi$, we have $f(J)=(J-\xi I)g_\xi(J)$ with $g_\xi(\xi)\ne0$.
The two factors commute and the second is invertible, so $f(J)$ has
nilpotence index $\ell$. On this block $\norm{J^m}\asymp m^{\ell-1}$.
On every interior block $f(J)=0$ and the powers are bounded.
Since $T^m$ itself is a word of length $2m$, the four alternating
forms give the stated least degree, with $d=0$ when $N=0$.

\noindent\textbf{Step 3. Boundedness on the quotients.}
Since $\chi_{T^{(j)}}(z)=\det(zI-T^{(j)})$ divides $p$, the
multiplicities in $f$ suffice to annihilate all interior Jordan
blocks of $T^{(j)}$. The unit-circle roots remain simple in $f$.
Thus the powers on all quotients are bounded if and only if
$N^{(j)}=f(T^{(j)})=0$ for every $j$. These equalities imply the
trace conditions in \eqref{eq:two} because
\[
 \tr(Y_aN)=\sum_j\tr\big(Y_a^{(j)}N^{(j)}\big).
\]
Conversely, the trace conditions give $\tr(YN)=0$ for every $Y\in\A$.
Since $N\in\A$, Lemma~\ref{lem:trace} yields $N^{(j)}=0$ for every
$j$. The condition $N\ne0$ detects unbounded powers on the full space,
so Theorem~\ref{thm:main} proves \eqref{eq:two}.

\noindent\textbf{Step 4. Rational arithmetic.}
For rational inputs we can construct a rational basis of $\A$ as
described after \eqref{eq:trace-test}. To test $\rho(T)\le1$, we
count the distinct real roots in $(1,\infty)$ of the resultant
\begin{equation}\label{eq:resultant}
 \operatorname{Res}_z\!\left(p(z),z^n p(x/z)\right)
 =\prod_{i,j=1}^n(x-\lambda_i\lambda_j),
\end{equation}
where $\lambda_1,\ldots,\lambda_n$ are the roots of $p$ counted with
multiplicities. To obtain the identity we evaluate the second
polynomial at the roots of the monic first polynomial. If
$|\lambda_i|>1$, pairing $\lambda_i$ with its conjugate gives a root
$|\lambda_i|^2>1$ of the resultant in \eqref{eq:resultant}. Conversely, if
$\lambda_i\lambda_j\in(1,\infty)$, at least one factor has modulus
greater than one. We remove a possible factor $x-1$ from the
square-free part and apply Sturm's rule using only rational operations.
\end{proof}

For two modes we also have $\mu>0$ if and only if $\rho(T)>1$.
Indeed, $T=PQ$ is itself a projection product. If $\rho(T)\le1$,
the alternating forms give the polynomial bound \eqref{eq:word-poly}.
Any product of spectral radius greater than one would contradict
this bound upon repetition. We can therefore apply \eqref{eq:fast}
whenever at least one projector is nonzero. If $P=Q=0$, then
$G_p^\ee=-I/\ee$, $\mu=-1$, $N=0$ and $d=0$. In this case
$\lambda_0=\beta=\lim_{\ee\downarrow0}\lambda_\ee=-\infty$.

For the projectors in \eqref{eq:pq}, we have $p(z)=z(z-1)^2$,
$f(z)=z(z-1)$ and $N=T^2-T=E_{13}$, so $\tr(YN)=Y_{31}$.
Here the linear conditions in Proposition~\ref{prop:flows} are also
sufficient. Among all compatible flows, the exceptional set is given by
\[
 (D_P)_{31}=(D_Q)_{31}=0 .
\]
Necessity follows from \eqref{eq:two}. Conversely, under these
conditions $D_Re_1\in\R e_1$ for $R=P,Q$, since any vector in
$\im R$ with third coordinate zero is a multiple of $e_1$.
Also $D_Pe_2=0$ and $D_Qe_2=D_Qe_1$, since $Pe_2=0$, $Qe_2=e_1$
and $D_R=D_R R$. Thus all generators of $\A$ are upper triangular,
which proves sufficiency.
On this set,
\[
 \beta=\max_{R=P,Q}\max\{(D_R)_{11},(D_R)_{33}\},\qquad
 \lambda_\ee=\max\{\beta,-1/\ee\}.
\]
Indeed, the diagonal entries determine the periodic rates, and
\eqref{eq:count} bounds the triangular products as in \eqref{eq:counter}.
Replacing $D_P$ by $-P+E_{31}$ gives $\tr(D_P N)=1$.
Thus \eqref{eq:two} again yields equality with $\lambda_0=+\infty$,
as in the argument following \eqref{eq:return}.

At higher ranks the exceptional set can require nonlinear equations.
In dimension six take $\widetilde P=P\oplus P$ and
$\widetilde Q=Q\oplus Q$ from \eqref{eq:pq}, with
\[
 D_{\widetilde P}=-\widetilde P+aE_{41}+bE_{34},\qquad
 D_{\widetilde Q}=-\widetilde Q,\qquad a,b\in\R .
\]
Here \eqref{eq:polytest} gives $f(z)=z^2(z-1)$ and
$N=E_{13}+E_{46}$. Evaluating the traces for the two flow matrices
and for the square of $D_{\widetilde P}$ gives
\[
 \tr(D_{\widetilde P}N)=\tr(D_{\widetilde Q}N)=0,\qquad
 \tr(D_{\widetilde P}^2N)=ab .
\]
If $ab\ne0$, then \eqref{eq:two} and \eqref{eq:criterion-full} give
$\lambda_0=\beta=\lim_{\ee\downarrow0}\lambda_\ee=+\infty$.
If $ab=0$, we can order the two copies so that all four matrices
are upper triangular. Their diagonal entries then give $\beta=-1$
as in \eqref{eq:counter}, while the projection products remain
unbounded. In this two-parameter family the exceptional set is
therefore the union of the coordinate axes.

\subsection{Three modes with equal projector ranks}
In studying the convergence of matrix products,
Vladimirov~\cite[Section~7, p.~8]{Vladimirov} encodes
two $d\times d$ matrices $C_1,C_2$ by three rank-$d$ projectors on
$(\R^d)^3$. Take $M_1=I$, $M_2=C_1$, $M_3=C_2$ there and denote
his $A,B,C$ by $A,B_1,B_2$. Then
$AB_i(x,x,x)=(C_i x,C_i x,C_i x)$, so products of the $AB_i$
realize every word on the diagonal subspace.

In \eqref{eq:embed} we use two copies of $\R^d$. The projectors
$R_1,R_2$ have the same image, so $R_1R_2=R_2$, whereas $B_1B_2=0$.
To study \eqref{eq:question} we adjoin a shear that ensures
$\lambda_0=+\infty$ without changing whether some projection product
has spectral radius greater than one. To test whether $\lambda_0<0$
we use the encoding alone.

We use two undecidability results of Blondel and
Tsitsiklis~\cite[Section 2, Theorem 2]{BT}. For a pair of rational
square matrices of the same size, both product boundedness and the
condition that the joint spectral radius be at most one are undecidable.

The second condition is equivalent to $\rho(W)\le1$ for all finite
products $W$. Indeed, the joint spectral radius equals
$\limsup_{m\to\infty}\max_{|W|=m}\rho(W)^{1/m}$ by
\cite[p.~136]{BT}, where $|W|$ denotes word length.
If $\rho(W)>1$ for a single word, its powers give a lower bound
strictly greater than one.

\begin{theorem}\label{thm:decide}
For rational data of variable dimension there is no algorithm deciding
whether $\lim_{\ee\downarrow0}\lambda_\ee=\lambda_0$ in the extended
real line, even for three modes of the form \eqref{eq:commonA} with
equal projector ranks and the promise $\lambda_0=+\infty$.
Without that promise, it is also undecidable in this class whether
$\lambda_0<0$.
\end{theorem}
\begin{proof}
We first encode the two matrices by projectors. For the equality
problem we add a shear to guarantee the promised infinite exponent.
For the stability problem we use the projectors alone.

\noindent\textbf{Step 1. Encoding products.}
Let $C_1,C_2$ be rational matrices of the same size. We may assume
that they are distinct, since adjoining scalar blocks $0$ and $1/2$,
respectively, preserves both decision problems. If $d$ is the
resulting matrix size, we define three rank-$d$ projectors on
$\R^d\oplus\R^d$ by
\begin{equation}\label{eq:embed}
 R_0=\begin{pmatrix}I&0\\0&0\end{pmatrix},\qquad
 R_i=\begin{pmatrix}C_i&I-C_i\\ C_i&I-C_i\end{pmatrix}\quad(i=1,2).
\end{equation}
We factor $R_i=U_i L_i$ using the maps
\[
 \begin{aligned}
 U_0 x&=(x,0), & L_0(x,y)&=x,\\
 U_i x&=(x,x), & L_i(x,y)&=C_i x+(I-C_i)y\quad(i=1,2).
 \end{aligned}
\]
All $L_iU_j$ equal $I$ except $L_1U_0=C_1$ and $L_2U_0=C_2$.
In particular, $L_iU_i=I$, so each $R_i$ is idempotent of rank $d$.
Every nonempty product has the form
\[
 R_{j_m}\cdots R_{j_1}
   =U_{j_m} W L_{j_1},\qquad
 W=(L_{j_m}U_{j_{m-1}})\cdots(L_{j_2}U_{j_1}),
\]
where $W$ is a possibly empty product of $C_1,C_2$.
Since $UV$ and $VU$ have the same nonzero eigenvalues, the nonzero
eigenvalues of the projection product coincide with those of
$W L_{j_1}U_{j_m}$, again a product of $C_1,C_2$. Conversely, we
can recover any product of $C_1,C_2$ by the identity
\begin{equation}\label{eq:encode}
 R_0R_{i_m}R_0\cdots R_{i_1}R_0
 =\diag(C_{i_m}\cdots C_{i_1},0)\qquad(i_j\in\{1,2\}).
\end{equation}

\noindent\textbf{Step 2. Equality of the exponents.}
To impose the promise $\lambda_0=+\infty$, we take
\[
 \widetilde P_0=R_0\oplus P,\qquad
 \widetilde P_1=R_1\oplus Q,\qquad
 \widetilde P_2=R_2\oplus Q,
\]
where $P,Q$ are as in \eqref{eq:pq}. We use \eqref{eq:commonA} for
all three modes. Each projector has rank $d+2$, and the shear in
\eqref{eq:shear} ensures $\lambda_0=+\infty$. Every DAE product is
$\ep^{-t}$ times a projection product. The shear block of each nonempty
projection product has spectral radius one.

If $\rho(W)\le1$ for every product of the $C_i$, the other block has
spectral radius at most one by Step~1. Thus $\beta=-1$.
If some $\rho(W)>1$, then \eqref{eq:encode} gives a projection product
of spectral radius greater than one. Letting its total duration tend
to zero through positive values gives $\beta=+\infty$. By
Theorem~\ref{thm:main}, equality holds exactly in the second case.
An algorithm deciding equality would therefore decide whether the
joint spectral radius of the original pair is at most one.

\noindent\textbf{Step 3. Negativity of the DAE exponent.}
We now use only the $R_i$ in \eqref{eq:commonA}. By the factorization
in Step~1 and \eqref{eq:encode}, their products are bounded if and
only if the products of $C_1,C_2$ are bounded. In this case
$\lambda_0=-1$, since repeating one projection gives the matching
lower bound. Otherwise $\lambda_0=+\infty$ by \eqref{eq:criterion-full}.
Deciding whether $\lambda_0<0$ would thus decide product boundedness.
\end{proof}

\section{Approach to a zero exponent from either side}\label{sec:zero}

If $\lambda_0=0$, then $\lambda_\ee\to0$ by Theorem~\ref{thm:main}.
By Theorem~\ref{thm:time}, $\lambda_\ee\le C\ee$ for $0<\ee\le1$.
Two examples with bounded projection products show the scope of this
estimate. A positive exponent of order $\ee$ shows that the bound is
sharp, and a negative exponent of order $\sqrt{\ee}$ rules out a
two-sided error estimate of order $\ee$.
We continue to write $k=1/\ee$.

\subsection{A positive exponent of order \texorpdfstring{$\ee$}{epsilon}}
In the first example the DAE flows are rotations on their consistency
spaces. For $z=(x,y)\in\R\times\R^3$ let
$\ell_i y=2y_i-\sum_{j=1}^3 y_j$ for $i=1,2,3$ and define
\begin{equation}\label{eq:rot}
 P_i(x,y)=(x,e_i\ell_i y),\qquad
 D_i(x,y)=(-\ell_i y,e_i x).
\end{equation}
Since $\ell_i e_i=1$, we have \eqref{eq:support} and $D_i^2=-P_i$.
On $\im P_i$ the pair $(x,y_i)$ rotates at unit speed.
At a switch from $i$ to $j\ne i$ the new coordinates are $(x,-y_i)$.
Thus both the rotations and the switches preserve Euclidean length
after the first projection. It follows that $\lambda_0=0$ and that
\[
 |z|_*=\max_i\norm{P_i z}_2
\]
is a norm satisfying $\norm{F_i(t)}_*\le1$. Indeed, positive
definiteness follows since $\ell_i y=0$ for all $i$ implies $y=0$.

For the perturbed system we will prove that
\begin{equation}\label{eq:pos}
 \frac{\sqrt{4k^2+3}-2k}{3}
 \le\lambda_\ee\le\sqrt{k^2+1}-k .
\end{equation}
For the upper bound, let $\theta=\arctan(1/k)$. Using
$F_i(\theta)=\cos(\theta)P_i+\sin(\theta)D_i$, we can write
\[
 G_i^\ee=\sqrt{k^2+1}\,F_i(\theta)-kI .
\]
As in Lemma~\ref{lem:euler}, the exponential series gives
\[
 \norm{F_i^\ee(t)}_*
 \le\ep^{-kt}\exp\!\big(t\sqrt{k^2+1}\big).
\]
Multiplying over successive intervals gives the same estimate for
every product of duration $t$.

For the lower bound, let $B$ be the mean of the three generators.
Under $\dot z=Bz$ the variables $x$ and $S=\sum_i y_i$ satisfy
\[
 \frac{\dt}{\dt t}\binom{x}{S}
 =\begin{pmatrix}0&1/3\\1&-4k/3\end{pmatrix}\binom{x}{S}.
\]
Since $z\mapsto(x,S)$ is onto, the positive eigenvalue of this
quotient is an eigenvalue of $B$. Applying \eqref{eq:average} proves
\eqref{eq:pos}. The lower and upper bounds are asymptotic to $\ee/4$
and $\ee/2$, respectively.

\subsection{An exact negative exponent of order \texorpdfstring{$\sqrt{\ee}$}{square root of epsilon}}
In the second example, short visits to one mode repeatedly remove
a coordinate while dissipating arbitrarily little energy in the DAE.
Under relaxation the removal takes time. Consider the matrices
\begin{equation}\label{eq:negative-modes}
 \begin{aligned}
 A&=\begin{pmatrix}0&-1\\1&-1\end{pmatrix},&
 P_1&=\diag(1,1,0),&D_1&=\diag(A,0),\\
 B&=\diag(-1,-k),&
 P_2&=\diag(1,0,0),&D_2&=-P_2 .
 \end{aligned}
\end{equation}
The perturbed generators on the first two coordinates are $A$ and
$B$. The last coordinate decays at rate $k$ in both modes.
Each $P_i$ is an orthogonal projector. Since $A^\top+A=\diag(0,-2)$,
both DAE flows are nonexpansive in the Euclidean norm. Hence $\lambda_0\le0$.
For the reverse inequality, consider the periodic signal that uses
mode 1 for $u>0$ and mode 2 for $u^2$ in each period. The multiplier
on the first coordinate axis is
\[
 \ep^{-u^2}(\ep^{uA})_{11}
 =\ep^{-u^2}\big(1-u^2/2+O(u^3)\big).
\]
Its logarithm divided by $u+u^2$ tends to zero as $u\downarrow0$,
so $\lambda_0=0$.

For the perturbed system we claim that for every $k\ge9$,
\begin{equation}\label{eq:neg}
 \lambda_\ee=-\frac{2\sqrt{k}+1}{k+2\sqrt{k}}
            =-2\sqrt{\ee}+O(\ee).
\end{equation}
We prove the upper bound with a common quadratic form and attain
the same rate for a convex combination of the generators. Let
\[
 q=\frac{1}{1+\sqrt{k}},\quad
 \delta=\frac{2\sqrt{k}+1}{k+2\sqrt{k}},\quad
 c=\frac{2q}{1+q^2}.
\]
Consider the matrix $H$ and vector $w$ given by
\[
 H=\begin{pmatrix}1&-c\\-c&1\end{pmatrix},\quad
 w=\binom{-q}{1}.
\]
Since $0<c<1$, $H$ is positive definite. Direct multiplication gives
\begin{equation}\label{eq:certificates}
\begin{aligned}
 -\tfrac12(A^\top H+HA)-\delta H
     &=\frac{1-2\delta}{1+q^2}\,ww^\top,\\
 -\tfrac12(B^\top H+HB)-\delta H
     &=(k-\delta)\,ww^\top .
\end{aligned}
\end{equation}
Both coefficients are nonnegative for $k\ge9$ since
$k-2\sqrt{k}-2>0$. Along a solution $y$ on the first two coordinates
in either mode we therefore have
\[
 \frac{\dt}{\dt t}(y^\top H y)\le-2\delta\,y^\top H y.
\]
The corresponding norm decays at least as fast as $\ep^{-\delta t}$.
Since $k\ge\delta$, including the last coordinate gives
$\lambda_\ee\le-\delta$.

For the lower bound let $v=(1,q)^\top$. Then
\[
 \det[v,Av]=1-q+q^2>0,\qquad \det[v,Bv]=-(k-1)q<0 .
\]
By linearity in the second column there is a convex combination $C$
of $A,B$ with $\det[v,Cv]=0$, so $Cv=\gamma v$ for some real $\gamma$.
Since $w^\top v=0$, evaluating the same combination of
\eqref{eq:certificates} on $v$ gives
$-\gamma v^\top H v=\delta v^\top H v$. Thus $\gamma=-\delta$.
The corresponding average of the full generators has this eigenvalue,
so \eqref{eq:average} proves \eqref{eq:neg}. Every sufficiently small
perturbation is therefore exponentially stable, with a decay rate
tending to zero.

\section*{Declaration of AI use}
OpenAI GPT-6.3 Astra accessed through Codex was used to assist in
developing mathematical arguments, checking symbolic calculations,
drafting and revising the manuscript, and reviewing the proofs and
reproducibility materials. The author takes responsibility for the
mathematical conclusions and the final content of the manuscript.

\end{document}